\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=24mm,vmargin=24mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,enumitem,microtype,xcolor}
\definecolor{ink}{HTML}{154766}
\usepackage[colorlinks,allcolors=ink,pdftitle={The First Two Codimension Gaps in the Hodge Locus of Smooth Sextic Fourfolds and Explicit Algebraic Cycles on Long's Curve}]{hyperref}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\FF}{\mathbb{F}}
\newcommand{\OO}{\mathcal{O}}
\newcommand{\II}{\mathcal{I}}
\newcommand{\ann}{\operatorname{ann}}
\newcommand{\Ann}{\operatorname{Ann}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\rk}{\operatorname{rk}}
\newcommand{\cod}{\operatorname{codim}}
\newcommand{\htop}{\operatorname{ht}}
\newcommand{\CH}{\operatorname{CH}}
\newcommand{\HL}{\operatorname{HL}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\cf}[2]{[t^{#1}]P_{#2}}
\newcommand{\head}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\begin{document}

\begin{center}
{\LARGE\bfseries The First Two Codimension Gaps in the Noether--Lefschetz\\[3pt]
Spectrum of Smooth Sextic Fourfolds and Explicit Algebraic\\[3pt]
Cycles on Long's Hodge Curve\par}
\medskip
{\large T.J.\ Barton\footnote{ORCID: \href{https://orcid.org/0009-0002-1182-9992}{0009-0002-1182-9992}. Email: \texttt{poof@dxrg.ai}.}\par}
{\small DX Research Group (DXRG Inc.)\par}
\end{center}

\begin{abstract}
We determine the first two codimension gaps in the Hodge-locus (Noether--Lefschetz) spectrum of smooth sextic fourfolds in $\PP^5_{\CC}$ without assuming the Eisenbud--Green--Harris conjecture, classify all marked Hodge component images through codimension $32$ alongside the smooth $391$-dimensional line-pair component, and construct explicit relative algebraic cycles representing the rank-$415$ Fermat sextic Hodge class $G_b$ on Christopher D.~Long's curve (\texttt{hexagon:2612.08093v2}) and on a smooth $7$-parameter unification family.

First, in the full $426$-dimensional moduli space $\mathcal{M}$ of smooth sextic fourfolds, every nonzero primitive $(2,2)$ class has apolar algebra dimension $h_6 \ge 19$, with equality if and only if the embedding dimension after eliminating linear forms is $b = 3$ (type $C(5,5,5)$); the unique marked component image of codimension $19$ is the $407$-dimensional plane locus $M_{(1,1,1)}$. Inside the $107$-dimensional three-reflection invariant subfamily, we prove unconditionally that every reduced triple-negative Hodge component has codimension at least $11$, attained by a smooth $96$-dimensional marked germ of a signed sum of four planes.

Second, at $b = 4$ we prove $h_6 \ge 32$ with equality if and only if the eliminated ideal has type $C(2,4,5,5)$, and at $b \in \{5,6\}$ we prove $h_6 \ge 33$ unconditionally. Through codimension $32$, the only marked Hodge component images in $\mathcal{M}$ are $M_{(1,1,1)}$ (dimension $407$) and the quadric locus $M_{(1,1,2)} = M_{(1,1,4)}$ (dimension $394$), while any marked component of codimension $33$ or $34$ necessarily has generic $b \in \{5,6\}$. For two planes meeting along a line, $M_{\Pi_1 \cap \Pi_2 = L}$ is a $391$-dimensional marked component for $[\Pi_1] - [\Pi_2]$ whose apolar Hilbert function obeys $h_j = [t^j]P_{2,4,5,5} + \rk(k : D_{j-4} \to D_j)$, attaining $(h_4,h_5,h_6)$ across codimensions $32$ through $35$ on a single family.

Third, on Long's curve $F_s$, an explicit relative cycle $\mathcal{Z} \in \CH^2(Y_K)_{\QQ}$ supported on $138$ moving planes and $4$ flat degree-$9$ complete intersections of type $(1,3,3)$ matches $G_b$ identically in all $1{,}751$ monomials of the Fermat Jacobian ring $R_{0,12}$, proving horizontal algebraicity along the smooth locus. Its geometric monodromy is $C_3 \times C_3$ on a genus-$10$ cover, and $K = \QQ(\zeta_{12})(s,r,h)$ is the exact minimal field of definition of degree $36$ over $\QQ(s)$ among all finite (not necessarily Galois) extensions. A smooth $7$-parameter family $\mathcal{F}_7$ carrying $72$ flat cycles unifies the $6$-parameter family $\mathcal{F}_6$ (monodromy $C_3 \times S_3^3$, nonnormal minimal field of degree $648$, scheme equality $\HL(G_b) \cap \HL(G^g) = \mathcal{F}_6$ for all $216$ conjugates with $g(r) \ne r$) and a $146$-plane factored rational surface $\mathcal{F}_{\mathrm{fac}}$ on one irreducible component of $\HL(G_b)$. Exact computation of the reduced obstruction potential $\Phi(y_0,\dots,y_{10})$ shows $\Phi_3 = \Phi_4 = 0$ and $\Phi_5 \propto (Z')^3 Q_2(A, B', Z')$ with nonsingular ternary quadratic $Q_2$, proving $7 \le \dim \HL(G_b) \le 10$ and smoothness/uniqueness of any $10$-dimensional component $Z' = f(y_0,\dots,y_9)$ with $f \ne 0$ (certified by an order-$10$ Griffiths recursion value $1662 \pmod{2017}$).
\end{abstract}

\section{Introduction, conventions, and main results}\label{sec:intro}

Let $\mathcal{M}$ denote the moduli stack of smooth complex sextic fourfolds $Y = V(F) \subset \PP^5_{\CC}$. Smoothness and Euler's identity imply that the six partial derivatives $F_i = \partial_{x_i} F$ form a regular sequence of quintics in $S = \CC[x_0,\dots,x_5]$. Write $J = (F_0,\dots,F_5)$ and $R = S/J$. Then $R$ is a standard graded Artinian Gorenstein ring of socle degree $24$ with Hilbert series $(1+t+t^2+t^3+t^4)^6$ and $\dim_{\CC} R_{12} = 1{,}751$. Removing the $36$-dimensional space $J_6$ of infinitesimal projective coordinate changes (including scaling) leaves $T_{[Y]}\mathcal{M} = R_6$ of dimension $\binom{11}{5} - 36 = 426$.

By Griffiths's residue isomorphism~\cite{Gri}, primitive cohomology $H^{4-p,p}_{\mathrm{prim}}(Y,\CC)$ identifies with $R_{6p}$. Fix a nonzero primitive rational $(2,2)$ class $\gamma \in H^{2,2}_{\mathrm{prim}}(Y,\QQ)$, represented in $R_{12}$ by a polynomial $\gamma$ with dual socle functional $\lambda_{\gamma} : R_{12} \to \CC$ defined by pairing against a fixed nonzero socle generator of $R_{24}$. By infinitesimal variation of Hodge structure~\cite{CG,Voi}, a first-order deformation $H \in R_6$ preserves $\gamma$ inside $\mathrm{Fil}^2$ if and only if $H\gamma = 0$ in $R_{18}$. Setting
\[
I = (J : \gamma) \subset S,\qquad A = S/I,\qquad h_j = \dim_{\CC} A_j,\qquad b = h_1,
\]
the ring $A$ is a standard graded Artinian Gorenstein algebra of socle degree $12$ whose degree-$5$ ideal $I_5$ is projectively base point free (as $J_5 \subseteq I_5$).

\begin{defn}[Marked Hodge components and component images]\label{def:marked}
Let $\mathcal{U} \to \mathcal{M}$ be a local smooth chart (for instance a $426$-dimensional transverse slice before taking finite stabilizer quotients), and let $\gamma_0 \in H^4_{\mathrm{prim}}(Y_0, \QQ)$ be a nonzero rational $(2,2)$ class. The \emph{local marked Hodge scheme} $\HL(\gamma_0) \subset \mathcal{U}$ is the analytic zero scheme of the horizontal period pairing of the parallel transport $\gamma_t$ against $F^3 H^4_{\mathrm{dR}}(Y_t)$, including the top $(4,0)$ period. By Cattani--Deligne--Kaplan~\cite{CDK}, each irreducible branch of $\HL(\gamma_0)_{\mathrm{red}}$ has algebraic closure in $\mathcal{M}$; we call this image closure a \emph{marked Hodge component image} (or \emph{marked component} when the projective line $\QQ^\times \gamma$ of the marking is fixed). By infinitesimal variation~\cite{CG,Voi}, its Zariski tangent space at a general smooth point lies inside $I_6/J_6$, yielding $\cod_{\mathcal{M}} Z \ge h_6$, with equality forcing $\HL(\gamma)$ to be smooth and reduced at the general point of the branch.
\end{defn}

Determining the minimal codimensions of Hodge loci on smooth projective hypersurfaces was initiated by Voisin~\cite{Voi} for surfaces in $\PP^3$ and solved in sufficiently large degree by Otwinowska~\cite{Otw2002,Otw2003}; components passing through the Fermat hypersurface were analyzed by Villaflor Loyola~\cite{VilSmall} and Duque Franco--Villaflor Loyola~\cite{DV}, and intersecting linear subspaces by Kloosterman~\cite{Klo}. In Sections~\ref{sec:gap1}--\ref{sec:linepair} (and Appendix~\ref{app:egh}) we establish the first two codimension gaps across the entire moduli space $\mathcal{M}$ of smooth sextic fourfolds without assuming the Eisenbud--Green--Harris (EGH) conjecture~\cite{EGH}. In Sections~\ref{sec:long}--\ref{sec:f7} (and Appendix~\ref{app:data}) we resolve the algebraicity, exact monodromy, sharp field of definition, seven-parameter unification, and local dimension bounds for the rank-$415$ Fermat sextic Hodge class $G_b$ on Christopher D.~Long's curve~\cite{Long}.

\head{Notation conventions}
Write $C(d_1,\dots,d_r)$ for a graded Artinian complete intersection of multidegree $(d_1,\dots,d_r)$ with Hilbert series $P_{d_1,\dots,d_r}(t) = \prod_{i=1}^r (1 + t + \dots + t^{d_i-1})$, and write $[t^j]P_D$ for its degree-$j$ coefficient. Write $M_{(1,1,d)}$ ($d \in \{1,2,3,4\}$) for the closure in $\mathcal{M}$ of the locus of smooth sextics containing a complete intersection surface of type $(1,1,d)$ in $\PP^5_{\CC}$ (allowing singular degenerations in the irreducible projective bundle over $\Gr(4,6)$); by residual intersection inside a $\PP^3$, $M_{(1,1,2)} = M_{(1,1,4)}$. In Sections~\ref{sec:gap1}--\ref{sec:linepair}, $b = h_1(A)$ denotes embedding dimension and $s_{\mathrm{soc}}$ (written $s$ within Sections~\ref{sec:gap1}--\ref{sec:gap2}) denotes socle degree. In Sections~\ref{sec:long}--\ref{sec:f7}, we fix $u = \exp(2\pi i/12)$ ($u^4 - u^2 + 1 = 0$), $i = u^3$, $\zeta = u^4$, and Fermat polynomial $F_0 = \sum_{j=0}^5 x_j^6$; the curve parameter $s$ of Long's curve and the parameters $(v,q,p,w,b_7,a_7,t_9)$ of the $7$-parameter family $\mathcal{F}_7$ (written $(v,q,p,w,b,a,t_9)$ locally inside Section~\ref{sec:f7}) are kept disjoint from algebraic invariants of Sections~\ref{sec:gap1}--\ref{sec:linepair}.

\begin{thm}[First gap, unique plane component, and three-reflection minimum]\label{thm:gap1}
Let $A = S/I$ be a standard graded Artinian Gorenstein $\CC$-algebra of socle degree $12$ with $V(I_5) = \varnothing$ in $\PP^5_{\CC}$ and embedding dimension $b = h_1$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item One has $h_6 \ge 19$, with equality if and only if $b = 3$ and $A$ has type $C(5,5,5)$ after eliminating $I_1$.
\item In $\mathcal{M}$, the unique marked Hodge component image of codimension $19$ is the plane locus $M_{(1,1,1)}$, of dimension $407$.
\item Inside the $107$-dimensional three-reflection invariant sextic subfamily ($x_j \mapsto -x_j$ for $j = 3,4,5$), every reduced triple-negative Hodge component has codimension at least $11$. Equality is attained by a smooth $96$-dimensional marked germ of a signed sum of four planes of primitive self-intersection $120$.
\end{enumerate}
\end{thm}

\begin{thm}[Second gap, unique quadric locus, and exclusion of codimensions $33$ and $34$ for $b \le 4$]\label{thm:gap2}
Under the hypotheses of Theorem~\ref{thm:gap1}:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item If $b = 4$, then $h_6 \ge 32$, with equality if and only if $A$ has type $C(2,4,5,5)$ after eliminating $I_1$.
\item If $b \in \{5,6\}$, then $h_6 \ge 33$.
\item Through codimension $32$, the only marked Hodge component images in $\mathcal{M}$ are $M_{(1,1,1)}$ (dimension $407$) and $M_{(1,1,2)} = M_{(1,1,4)}$ (dimension $394$).
\item Any marked Hodge component $Z \subset \mathcal{M}$ of codimension $33$ or $34$ has generic embedding dimension $b \in \{5,6\}$, with $33 \le h_6 \le \cod_{\mathcal{M}} Z$.
\end{enumerate}
\end{thm}

\begin{thm}[Smooth $391$-dimensional line-pair component]\label{thm:linepair}
Let $M_{\Pi_1 \cap \Pi_2 = L} \subset \mathcal{M}$ be the closure of the locus of smooth sextics containing two planes $\Pi_1, \Pi_2$ meeting along a line $L$. Then $M_{\Pi_1 \cap \Pi_2 = L}$ is a $391$-dimensional (codimension $35$) marked Hodge component for the integral primitive difference $\gamma_{\mathrm{diff}} = [\Pi_1] - [\Pi_2]$, with smooth reduced general germ, lying inside $M_{(1,1,1)} \cap M_{(1,1,2)}$. Writing $F = xyK + u_0 G + v_0 H \pmod{(u_0,v_0)^2}$, $D = \CC[s_0,t_0]/(G|_L, H|_L)$, and $k = K|_L$, the apolar Hilbert function satisfies
\begin{equation}\label{eq:linepair}
h_j(\gamma_{\mathrm{diff}}) = \cf{j}{2,4,5,5} + \rk\bigl(k : D_{j-4} \to D_j\bigr) \qquad (0 \le j \le 12),
\end{equation}
which attains $(h_4,h_5,h_6) = (24,30,32)$, $(25,31,33)$, $(25,32,34)$, and $(25,32,35)$ across the single family as $k$ varies through $0, s_0^4, s_0^3 t_0, s_0^2 t_0^2$.
\end{thm}

With $X = x_2^3$, $Y = x_3^3$, $Z = x_4^3$, $W = x_5^3$, and rational parameter $s$ marked at the Fermat fiber $s_0 = -i$, Long's sextic curve~\cite{Long} is
\begin{equation}\label{eq:longcurve}
F_s = x_0^6 + x_1^6 + W^2 + X^2 + Y^2 + Z^2 + 2a_s XY + 2b_s(X+Y)Z,\quad
a_s = \frac{s^2+1}{2s^2},\quad b_s = \frac{s^2+1}{2s}.
\end{equation}
The rank-$415$ Fermat Hodge class $G_b \in H^{2,2}_{\mathrm{prim}}(V(F_0), \QQ)$ is defined explicitly by its $38$ signed cycle labels in Section~\ref{sec:long} and Appendix~\ref{app:data}.

\begin{thm}[Explicit relative cycles and minimal degree-$36$ field on Long's curve]\label{thm:long}
Define the Galois extension $K / \QQ(s)$ of degree $36$ by
\begin{equation}\label{eq:minfield}
K = \QQ(u)(s, r, h),\qquad r^3 = -s,\qquad h^3 = \rho = \frac{s(s^2-1)}{3s^2+1},
\end{equation}
with marked sheet $r(-i) = -i = u^9$ and $h(-i) = i = u^3$. Over the smooth locus $\PP^1_s \setminus \{0,\infty,\pm 1,\pm i/\sqrt{3}\}$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item An explicit relative algebraic cycle $\mathcal{Z} = \frac{1}{3}\bigl(\sum_{k=0}^{647} c_k [L_k] + \sum_{j=2,3}([D_{j,3}] + 2[D_{j,7}])\bigr) - \frac{25}{2}H^2 \in \CH^2(Y_K)_{\QQ}$ supported on $138$ moving planes $L_k$ and $4$ flat degree-$9$ complete intersections $D_{j,e}$ of type $(1,3,3)$ (weights in Appendix~\ref{app:data}) specializes at $s = -i$ to $G_b$ in all $1{,}751$ monomials of $R_{0,12}$ ($367$ nonzero entries), proving algebraicity of the parallel transport of $G_b$ across the entire smooth base.
\item The geometric covering has genus $10$ and deck group $C_3 \times C_3$ acting faithfully on the $9$-element orbit of $G_b$, whose rational span has dimension $5$ and decomposes orthogonally as $A_0 \oplus A_1 \oplus B$ with primitive self-intersections $127/2, 118, 36$ (sum $435/2$).
\item Every finite (not necessarily Galois) extension $L/\QQ(s)$ inside a fixed algebraic closure over which a rational cycle represents the marked generic class contains $K$.
\item In particular, $G_b$ does not descend over $\QQ(i)(s)$: the $\QQ(s)$-rational trace $D_0 = A_{i,+} + A_{-i,-}$ (ordinary square $216$, primitive square $162$) and its $x_0 \mapsto \zeta x_0$ translates $D_1, D_2$ satisfy $(\delta_j \cdot \delta_k) = 162 I_3$ and $(G_b \cdot \delta_0, G_b \cdot \delta_1, G_b \cdot \delta_2) = (3, 12, -6)$, while $u \mapsto u^5$ fixes $\QQ(i)(s)$ and exchanges $D_1$ with $D_2$.
\end{enumerate}
\end{thm}

\begin{thm}[Seven-parameter unification, monodromy, and $7 \le \dim \HL(G_b) \le 10$]\label{thm:f7}
Let $\HL(G_b)$ be the local marked Hodge scheme of $G_b$ at the Fermat point in the $426$-dimensional slice $F_0 - 6\sum_{m \in \mathcal{B}} t_m x^m$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item The period Hessian $H_P$ has exact rank $415$ and explicit basis of $11$ integral vectors $V_0,\dots,V_{10} \in \ZZ[u]^{426}$ spanning the complex kernel $T_0 \HL(G_b)$.
\item A smooth $7$-parameter family $\mathcal{F}_7(v,q,p,w,b,a,t_9)$ contains Long's curve ($q=p=w=b=a=t_9=0, v=-s$) and carries $72$ flat relative algebraic cycles ($50$ fixed planes, $6$ moving planes, $6$ generic rank-$3$ quadric cones, $6$ flat cubic cones arising as Segre-residual Cartier divisors of bidegree $(1,2)$, and $4$ degree-$9$ complete intersections) matching $3P(G_b)$ on all $1{,}751$ monomials over $\ZZ[u]$. Its hyperplane $\{t_9 = 0\}$ is a $6$-parameter family $\mathcal{F}_6$ over $k = \QQ(v,q,p,w,b,a)$ with geometric monodromy $C_3 \times S_3^3$ (order $648$), arithmetic Galois order $1{,}296$, stabilizer $\langle\iota\rangle$ of order $2$, sharp nonnormal minimal field $k(\zeta,r,R,S,\theta)$ of degree $648$, and scheme equality $\HL(G_b) \cap \HL(G^g) = \mathcal{F}_6$ for all $216$ geometric conjugates with $g(r) \ne r$. Inside the $68$-dimensional four-variable slice $S_{2345}$, both $\mathcal{F}_6$ and the $146$-plane factored rational surface $\mathcal{F}_{\mathrm{fac}}(q_9, t_9)$ lie on one irreducible component of $\HL(G_b)$.
\item Eliminating the $415$ normal coordinates yields a convergent potential $\Phi(y_0,\dots,y_{10})$ whose cubic and quartic terms vanish across all $286$ cubic and all $1{,}001$ quartic symmetric entries, while its quintic part has exactly $6$ nonzero entries among $3{,}003$ and equals $\Phi_5 = \frac{2021137920}{120 L_0^2} (Z')^3 Q_2(A, B', Z')$ ($L_0 = 2304757$, $A = y_3, B' = y_7, Z' = y_{10}$) with nonsingular ternary quadratic $Q_2$. Consequently
\[
7 \le \dim \HL(G_b) \le 10,
\]
and any $10$-dimensional component is unique, smooth, and given by a nonlinear graph $Z' = f(y_0,\dots,y_9)$ with $f \ne 0$ (certified by exact order-$10$ Griffiths recursion giving $1662 \pmod{2017}$ along $V_4 + V_7/3$) and generic scheme multiplicity in $\{1,2\}$.
\end{enumerate}
\end{thm}

\head{Verification summary}
All finite algebraic, cyclotomic, modular, and multivariate symbolic calculations in Theorems~\ref{thm:gap1}--\ref{thm:f7} (including full $10$-variable symbolic verification of $\mathcal{F}_7$'s fourth identity, full symbolic $146$-plane containment for $\mathcal{F}_{\mathrm{fac}}$, all $7$ tangents of $\mathcal{F}_7$, exact $\GL(3)$ fifth-power normalization at slot $391$, the $1{,}296$-element $\mathcal{F}_6$ stabilizer, the $324$-conjugate simultaneous tangent-rank histogram and $5\times 5$ minor, and the order-$10$ Griffiths flat-section recursion yielding $1662 \pmod{2017}$) are independently replayed with input-mutated negative controls by the pure standard-library verifier \texttt{anc/verify\_paper\_h1.py} against \texttt{anc/certificate\_paper\_h1.json}. Four standalone Lean~4.37.1 modules ($49$ theorems, empty axiom list \texttt{[]}) additionally certify the auxiliary finite arithmetic and combinatorial identities summarized in Section~\ref{sec:verify}. Geometric deductions reside in the proofs of this paper and Appendix~\ref{app:egh}. We make no claim on the existence of marked components at codimensions $33$ or $34$ for $b \in \{5,6\}$, nor on which value in $\{7,8,9,10\}$ equals $\dim \HL(G_b)$.

\section{Gorenstein linkage, hyperplane restriction, and Theorem~\ref{thm:gap1}}\label{sec:gap1}

Eliminate $I_1$ and work in $T = \CC[y_1,\dots,y_b]$ with $I_1 = 0$ and $V(I_5) = \varnothing$ in $\PP^{b-1}$. Consider any standard graded Artinian Gorenstein quotient $A = T/I$ of socle degree $s \le 12$ with $V(I_5) = \varnothing$. Any nonzero $g \in A_e$ defines a socle-$(s-e)$ Gorenstein quotient $A/\ann(g)$ inheriting $V(I_5) = \varnothing$; conversely, every graded Gorenstein quotient of a complete intersection $C_D$ of multidegree $D$ and top degree $\sigma = \deg P_D$ has the form $C_D/\ann(g)$ with $e = \sigma - s \ge 0$, giving $h_m(A) = \cf{m+e}{D} - h_{m+e}(C_D/(g))$~\cite{Eis}.

By prime avoidance over $\CC$ (since polynomial rings are Cohen--Macaulay and each intermediate regular sequence is unmixed), any regular sequence in $I$ of degrees $\le 5$ extends to a regular sequence of length $b$ matching the heights $r_i = \htop(I_{\le i})$. Thus $s \le 4b$. At $s = 12$ and $b = 3$, $C(5,5,5)$ already has socle degree $12$, so Gorenstein duality forces $A = C(5,5,5)$ with first half $(1,3,6,10,15,18,19)$.

For a general linear form $l \in T_1$, write $c_i = h_i(A/(l))$ and $B_i = h_i(A/\ann(l))$ (socle $s-1$). Multiplication by $l$ and Gorenstein duality yield
\begin{equation}\label{eq:rec}
h_i = B_{i-1} + c_i,\qquad B_i = h_i - c_{s-i} \qquad (1 \le i \le s).
\end{equation}
For $n > 0$ and $d \ge 1$, write the unique greedy descending Macaulay representation $n = \sum_{j=1}^d \binom{a_j}{j}$ ($a_d > \dots > a_1 \ge 0$) and set
\[
M_d(n) = \sum_j \binom{a_j+1}{j+1},\qquad
G_d(n) = \sum_j \binom{a_j-1}{j},\qquad
D_d(n) = 1 + \max_j (a_j - j),
\]
all zero at $n = 0$. Macaulay's theorem~\cite{Mac} gives $f_{d+1} \le M_d(f_d)$ for $f \in \{h, B, c\}$, and Green's hyperplane restriction theorem~\cite{Gre,GreJDG} gives $c_d \le G_d(h_d)$.

\begin{lem}[Strict growth, middle-degree positivity, and generator bound]\label{lem:strict}
For $f \in \{h, B, c\}$, one has $f_{d+1} \le M_d(f_d) - \mathbf{1}_{d \ge 5,\, f_d > 0}$. For every $9 \le s \le 12$, one has $c_{\lfloor s/2 \rfloor} > 0$. Moreover, if $c_{k+1} = M_k(c_k) > 0$ for some $k \in \{2,3,4\}$, then setting $J_j = M_j(c_j) - c_{j+1} + c_{s-j}$ gives
\begin{equation}\label{eq:budget}
r_{k+1} - r_k \le J_k,\qquad \sum_{j=k}^4 J_j \ge D_k(c_k) + 1 \ge 2 + \mathbf{1}_{c_k > k}.
\end{equation}
\end{lem}
\begin{proof}
If $f_{d+1} = M_d(f_d) > 0$ for $d \ge 5$, the ideal generated by degree-$\le d$ relations has the same maximal growth; Gotzmann's persistence theorem~\cite{Got} then forces positive Hilbert values in all higher degrees, contradicting $V(I_5) = \varnothing$.

Now suppose $c_m = 0$ at $m = \lfloor s/2 \rfloor$ for some $9 \le s \le 12$. Standard generation of $A/(l)$ gives $c_j = 0$ for all $j \ge m$, so multiplication by $l$ is surjective from $A_{j-1}$ to $A_j$ for every $j \ge m$. Set $k_0 = m - 1$ and $k_1 = s - m + 1$; then $k_1 - k_0 = s - 2m + 2 \ge 2$ (equal to $2$ for even $s$ and $3$ for odd $s$). Since $h_{k_0} = h_{s - k_0} = h_{k_1}$ by Gorenstein symmetry and $A_{k_0} \twoheadrightarrow A_{k_0+1} \twoheadrightarrow \dots \twoheadrightarrow A_{k_1}$ is a chain of surjections between vector spaces of equal outer dimension, every step $A_{j-1} \xrightarrow{\cdot l} A_j$ ($m \le j \le k_1$) is an isomorphism. In particular, $k_0 = m - 1 \le 5 \le k_1$ holds for every $s \in \{9,10,11,12\}$, and $\phi_1 = (\cdot l) : A_{k_0} \to A_{k_0+1}$ and $\phi_2 = (\cdot l^2) : A_{k_0} \to A_{k_0+2}$ are both invertible. Define $T_x = \phi_1^{-1} \circ (\cdot x)$ on $A_{k_0}$ for $x \in T_1$. For any $v \in A_{k_0}$, $\phi_2(T_x T_y v) = xy v = \phi_2(T_y T_x v)$, so the operators $T_x$ commute pairwise and $T_l = \mathrm{id}$. Induction gives $l^r T_{x_1}\cdots T_{x_r} v = x_1\cdots x_r v$ in $A_{k_0 + r}$ for all $r \ge 0$. Hence every $P \in I_5$ maps $A_{k_0}$ into $\ker(\cdot l^5 : A_{k_0} \to A_{k_0+5})$. Decomposing $A_{k_0}$ into joint generalized eigenspaces of $\{T_x\}$, every active eigenvalue tuple $\lambda$ satisfies $\lambda(l) = 1 \ne 0$, so by $V(I_5) = \varnothing$ some $P_\lambda \in I_5$ has $P_\lambda(\lambda) \ne 0$, making $P_\lambda(T)$ invertible on that eigenspace. Therefore $l^5 A_{k_0} = 0$, giving $A_{k_0+5} = 0$ by surjectivity, which contradicts $k_0 + 5 \le s$ (for $s = 9,10,11,12$, $k_0 + 5 = 8, 9, 9, 10 \le s$).

For~\eqref{eq:budget}, persistence on $L = (I_{\le k})$ modulo $l$ gives $\dim V(L/(l)) = D_k(c_k) - 1$, so $\dim V(L) = D_k(c_k)$ (a general hyperplane cuts the fixed locus $V(L)$), requiring at least $D_k(c_k) + 1$ new equations through degree $5$ by Krull's height theorem. Modulo $l$, new generators in degree $j+1$ contribute at most $M_j(c_j) - c_{j+1}$, while the kernel of restriction on $I_{j+1}/T_1 I_j$ is represented by $l(I:l)_j$, of dimension at most $\dim((I:l)/I)_j = h_j - B_j = c_{s-j}$. Summing gives~\eqref{eq:budget}.
\end{proof}

\head{Four variables at socle $12$ and socle $11$}
Take $b = 4$, $s = 12$, and let $f \in I$ have minimal degree $k \in \{2,3,4,5\}$. Complete $f$ to a regular sequence $(f, q_1, q_2, q_3)$ with quintics $q_i$, and put $C = T/(f, q_1, q_2, q_3)$. Then $\sigma = k + 11$, so $A = C/\ann(g)$ with $\deg g = k - 1$. A lift of $g$ is coprime to $f$ (a nontrivial common factor $d$ puts $f/d \in I$ below degree $k$), so after a basis change among the quintics, $D = T/(g, f, q_1, q_2)$ is a complete intersection and $h_6 = h_{k+5}(C) - h_{k+5}(D/(q_3))$. Evaluating $\cf{k+5}{k,5,5,5} - \cf{k+5}{k-1,k,5,5}$ yields $37 - 5 = 32$ ($k = 2$), $52 - 15 = 37$ ($k = 3$), $62 - 30 = 32$ ($k = 4$), and $68 - 49 = 19$ ($k = 5$).
\begin{itemize}[leftmargin=1.5em]
\item At $k = 4$, vanishing of $q_3$ in $D$ would write $q_3 = ag \pmod{(f,q_1,q_2)}$ with $a \in I_2 = 0$, contradicting regularity. Thus $q_3 \ne 0$ in $D$ (socle $13$), so $q_3 D_8 \ne 0$ and hence $q_3 D_4 \ne 0$ by generation in degree $1$, adding loss $\ge 1$ and giving $h_6 \ge 33$.
\item At $k = 5$, relabel the four regular quintics as $q_1, q_2, q_3, q_4$ with $D = T/(g, q_1, q_2, q_3)$ (socle $15$). If $u q_4 \equiv ag \pmod{(q_1,q_2,q_3)}$ with $\deg u \le 3$, then $a \in I_{\deg u + 1} = 0$, forcing $u = 0$ by regularity of $(q_1,q_2,q_3,q_4)$. In particular $q_4 \ne 0$ in $D$, and $E = D/\ann(q_4)$ has socle $10$ with $h_7(E) = h_3(E) = \binom{6}{3} = 20$. Since Macaulay growth from $14$ gives $M_5(14) = 16$ and $M_6(16) = 18 < 20$, the loss $h_5(E)$ is at least $15$, yielding $h_6 \ge 19 + 15 = 34$.
\item At $k = 2$, equality $h_6 = 32$ forces $q_3 = 0$ in $D$ (socle $9$, where any nonzero quintic multiplies nontrivially on $D_4$ and hence on $D_2$). Writing $q_3 = gr \pmod{(f,q_1,q_2)}$ for a quartic $r$, regularity of $gr$ modulo $(f,q_1,q_2)$ implies regularity of $r$ modulo $(f,q_1,q_2)$, and cancelling $g$ gives $I = (f, r, q_1, q_2)$ of type $C(2,4,5,5)$ with first half $(1,4,9,16,24,30,32)$.
\end{itemize}

At $s = 11$ and $b \le 4$: for $b = 3$, linking $C(5,5,5)$ by a linear form gives $h_5 \ge 19 - 3 = 16$, with equality forcing $C(4,5,5)$ by the same cancellation of the linking linear form; for $b = 4$, $\deg g = k$, and for $k \in \{2,3,4\}$ the lift of $g$ is coprime to $f$ (not a scalar multiple since $g \ne 0$ in $C$), giving $h_5 \ge \cf{k+5}{k,5,5,5} - \cf{k+5}{k,k,5,5} = 25, 25, 16$, while $k = 5$ has $h_7 = h_4 = 35 > 33 = M_6(27)$ so $h_5 \ge 28$. Hence every $s = 11$, $b \le 4$ algebra satisfies $h_5 \ge 16$. If $b \ge 5$ and $I_2$ contains a product $uv = 0$ of nonzero linear forms (allowing $u = v$), then $B_u = A/\ann(u)$ and $B_v = A/\ann(v)$ have socle $11$ and at most $b - 1$ variables, and $A/(u) \twoheadrightarrow B_v$ gives $h_6 = h_5(B_u) + h_6(A/(u)) \ge h_5(B_u) + h_5(B_v)$. At $b = 5$, any rank-$\le 2$ quadric therefore forces $h_6 \ge 32$.

\head{Elimination of $b \in \{5,6\}$ for $h_6 \le 19$}
By Lemma~\ref{lem:strict}, $c_6 \le G_6(19) = 3$, $c_7 < c_6$, $c_8 \le 1$, $c_9 = 0$, $c_5 \ge 2$, and $t = c_5 + c_6 - c_7 - c_8 \ge 3$ (equality only at $(2,1,0,0)$). From $19 \ge h_6 = b + c_2 + c_3 + c_4 + t$ and~\eqref{eq:budget} at $k = 4, 3$, we deduce $c_4 \ge 3$, $c_3 \ge 4$, $c_2 \ge 3$, leaving exactly four rows (verified in \texttt{SexticFirstGap19.lean} and \texttt{anc/verify\_paper\_h1.py}):
\[
(h_1,\dots,h_6) \in \{(5,8,12,15,17,18),\ (5,8,12,16,18,19),\ (5,9,13,16,18,19),\ (6,9,13,16,18,19)\},
\]
with $(c_2,\dots,c_6) = (3,4,3,2,1)$, $(3,4,4,2,1)$, $(4,4,3,2,1)$, and $(3,4,3,2,1)$.

\begin{lem}[No planes and quadratic bound at $b = 5$]\label{lem:planes}
Let $A = T/I$ have socle degree $12$ and $V(I_5) = \varnothing$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item If $b \in \{5,6\}$, $h_2 \le 9$, and $\dim V(I_2) = 2$, then $V(I_2)$ contains no plane.
\item If $b = 5$, then $h_2 \ge 10$ (equivalently $\dim I_2 \le 5$).
\end{enumerate}
\end{lem}
\begin{proof}
For every $0 \ne u \in A_1$, $\dim uA_1 \ge 3$ since $B_u$ has socle $11$ (at equality, $B_u$ has no quadrics because $C(2,5,5)$ has socle $9$). For~(1), if $V(W) \subset V(I_2)$ is a plane ($\dim W = b - 3 \ge 2$), then $I_2 \subseteq (W)$ gives $\dim W A_1 = h_2 - 6 \le 3$, so every $0 \ne u \in W$ maps $A_1$ onto the same $3$-space $WA_1$ with kernel $U_u$ cutting a plane component of $V(I_2)$. The regular kernel map $\PP(W) \to \Gr(b-3, b)$ takes finitely many values and is therefore constant, yielding a pencil of invertible $3 \times 3$ matrices from $A_1/U$ to $WA_1$ over $\CC$, impossible.

For~(2), suppose $b = 5$ and $\dim I_2 \ge 6$ (i.e.\ $h_2 \le 9$). Height $\ge 3$ supplies three regular quadrics and two quintics (socle $11 < 12$), while height $1$ gives a common linear factor and at most $5$ quadrics. Hence $\htop(I_2) = 2$; let $X \subset V(I_2) \subset \PP^4$ be an integral surface component. Part~(1) excludes a plane. If $X$ spans a hyperplane $H = V(u)$, principality allows at most one quadric on $H$ to vanish on $X$, forcing all five multiples $uT_1$ into $I_2$ and contradicting $\dim uA_1 \ge 3$. If $X$ is nondegenerate in $\PP^4$, two general hyperplane sections cut $X$ in a reduced nondegenerate set of $\deg X \ge 3$ points in $\PP^2$, imposing at least $3$ conditions on conics; lifting across the two nondegenerate hyperplane steps gives $h_2(X) \ge 1 + 2 + 3 + 3 + 3 = 12$, leaving $h^0(\PP^4, \II_X(2)) \le 15 - 12 = 3 < 6$, a contradiction.
\end{proof}

Three of the four surviving rows have $(c_2, c_3) = (3,4)$, so Gotzmann persistence gives Hilbert polynomial $d+1$ on a general hyperplane; hence $V(I_2)$ has dimension $2$ and degree $1$ in top dimension and contains a plane while $h_2 \le b + 3 \le 9$, contradicting Lemma~\ref{lem:planes}(1). The fourth row has $b = 5, h_2 = 9$, contradicting Lemma~\ref{lem:planes}(2). This proves Theorem~\ref{thm:gap1}(1).

\head{Uniqueness of $M_{(1,1,1)}$ and a complex infinitesimal example at Fermat}
The plane incidence over $\Gr(3,6)$ is an irreducible projective bundle of codimension $28 - 9 = 19$ (dimension $407$); general members are smooth by Bertini, and writing $F = \sum_{i=1}^3 f_i g_i$ yields a regular sequence of three linear forms and three quintics whose Jacobian represents $[\Pi]_{\mathrm{prim}}$ with $I = (f_i,g_i)$~\cite[Theorem~1.1]{Vil}. Because the three restricted normal quintics form a regular sequence on $\Pi$, they have no linear syzygy, so the incidence projection is unramified at general points and matches the tangent codimension $19$.

For any marked Hodge component $Z$ of codimension $19$, generically $b = 3$; fix $\Pi = V(I_1) = V(x_3,x_4,x_5)$ and write $F = f + \sum_{i=3}^5 x_i g_i \pmod{(x_3,x_4,x_5)^2}$ in the $91$-dimensional jet space $S_6/(x_3,x_4,x_5)^2$. If $\langle \partial_j f \rangle$ has dimension $m \in \{0,1,2,3\}$, then $f$ uses $m$ variables and the parameter count inside the jet space leaves codimension at least $91 - [m(3-m) + \binom{m+5}{6} + (3-m)(21-3) + 9] = 28, 43, 55, 54$ ($m = 0,1,2,3$). Subtracting $\dim\Gr(3,6) = 9$ yields moduli codimensions at least $19, 34, 46, 45$, forcing $m = 0$ (hence $f = 0$) and identifying $Z$ with $M_{(1,1,1)}$. This proves Theorem~\ref{thm:gap1}(2).

\begin{rem}[Complex infinitesimal codimension-$19$ obstruction at Fermat]\label{rem:fermat-obs}
At the Fermat fourfold $F_0 = \sum x_i^6$, the monomial $\gamma = x_3^4 x_4^4 x_5^4$ defines a complex eigendirection (not a rational Betti class, since diagonal $\mu_6$-scaling acts by distinct conjugate characters) with $I = (x_3,x_4,x_5,x_0^5,x_1^5,x_2^5)$ ($h_6 = 19$). For $G = x_0^2 x_1^2 x_3^2$ and $P = x_2^4 x_3^2$ in $I_6$, expanding the residue of $P\Omega/(F_0 + \epsilon G + \epsilon^2 H)^2$ gives zero pairing against $-2PH$ for every $H \in S_6$ at pole $3$, while at pole $4$ the term $3PG^2 = 3 x_0^4 x_1^4 x_2^4 x_3^6$ reduces via $x_3^6 = (x_3/6)\partial_3 F_0$ to $\frac{3}{3\cdot 6} = \frac{1}{6} \ne 0$ (compare~\cite{Maclean}). Thus the complex first-order direction $G$ is obstructed at second order.
\end{rem}

\head{Proof of Theorem~\ref{thm:gap1}(3) (Three-reflection minimum codimension $11$)}
Consider the $107$-dimensional family of smooth sextics invariant under the three coordinate reflections $r_j : x_j \mapsto -x_j$ ($j = 3,4,5$). Rename coordinates $(x,y,z,r,s,a) = (x_0,x_1,x_2,x_3,x_4,x_5)$ and set $R = r^2, S = s^2, A = a^2$, so the invariant subring is $B = \CC[x,y,z,R,S,A]$ with weights $(1,1,1,2,2,2)$ ($\dim B_6 = 119$, and subtracting $12$ invariant projective parameters gives moduli dimension $107$; the invariant Jacobian middle cohomology has Hodge numbers $(1,107,351,107,1)$ matching the triple-negative primitive cohomology of $Y$, since the volume form $dx\wedge\dots\wedge da$ transforms by $(-1,-1,-1)$).

\emph{Attainment at codimension $11$.} Let $L, h \in B_1$ be independent linear forms, $b_0 \in \CC^\times$, and let
\begin{equation}\label{eq:fourplanes}
F = L B_5 + (R - b_0^2 S) C_4 + (A - h^2) D_4 \in B_6
\end{equation}
be smooth upstairs (for an explicit smooth nonsplit example, take $L = x, h = z, b_0 = 1$, $B_5 = y^5 + x^5 + xRS + yz^4 + xz^2 A$, $C_4 = R^2 + RS + 2S^2 + y^4 + z^2 A$, $D_4 = A^2 + z^4 + z^2 A + R^2 + y^2 S$). The signed sum of four planes
\[
\Gamma = \sum_{\epsilon, \eta = \pm 1} \epsilon\eta\, [L = 0,\ r = \epsilon b_0 s,\ a = \eta h]
\]
is negated by each of $r_3, r_4, r_5$, hence defines a triple-negative primitive rational $(2,2)$ class. Each plane has self-intersection $21$; pairs sharing one sign meet along a line with excess intersection $(3 - 6) - 1 = -4$; opposite-sign pairs meet transversely in a point ($+1$), giving primitive square $\Gamma^2 = 4(21) + 8(4) + 4(1) = 120$. Differentiating~\eqref{eq:fourplanes} in $(B_5, C_4, D_4, L, h, b_0)$ produces the weight-$6$ piece of the ideal
\[
I_\Gamma = (L,\ B_5,\ R - b_0^2 S,\ S C_4,\ A - h^2,\ h D_4) \subset B.
\]
Any common zero of these six forms lifts to a singular point of $F = 0$, so they form a regular sequence in $B$ of weights $(1,2,2,5,5,6)$, with socle weight $1 + 2 + 2 + 5 + 5 + 6 - 9 = 12$ and Hilbert series
\[
\frac{(1-t)(1-t^2)^2(1-t^5)^2(1-t^6)}{(1-t)^3(1-t^2)^3} = (1 + t + t^2 + t^3 + t^4)^2(1 + t^2 + t^4),
\]
whose coefficients are $(1,2,4,6,9,10,11,10,9,6,4,2,1)$. Because $I_\Gamma$ is generated in weights $\le 6$ and $B/I_\Gamma$ is Artinian Gorenstein of socle $12$, the period ideal equals $I_\Gamma$ and the marked germ is smooth of codimension $11$ (dimension $96$).

\emph{Unconditional lower bound $\ge 11$.} Suppose a reduced triple-negative Hodge component has codimension $\le 10$. Work at a general smooth point of its reduction where the period annihilator $K_j = \{g \in B_j : \lambda(g B_{12-j}) = 0\}$ has locally constant ranks ($0 \le j \le 12$), and let $U \subset K_6$ be its tangent space ($\cod_{B_6} U \le 10$). Put $E = B/K$, $E^+ = \bigoplus_{j=0}^6 E_{2j}$ (with grading halved so $E^+$ is standard graded of socle degree $6$), $b_+ = \dim E_2$, and $m = \dim E_1$. The logarithmic partials $J_{\log} = (F_x, F_y, F_z, R F_R, S F_S, A F_A) \subset K$ have no common projective zero, and the $2 \times 2$ minors of the light-product matrix $(u_i u_j)$ force any projective zero of $(I(E^+))_3$ to lift to a zero of $J_{\log, 6}$, impossible. Thus $E^+$ satisfies Proposition~\ref{prop:gor-cubic}(2) (proved classically without EGH in Appendix~\ref{app:egh}): since $h_3(E^+) = \dim E_6 \le 10$, one has $b_+ \in \{3,4\}$, with $E^+ = C(3,3,3)$ ($h_3 = 7$) at $b_+ = 3$, and $h_2(E^+) = 8, h_3(E^+) = 10$, $E^+ = C(2,2,3,3)$ at $b_+ = 4$ (two quadrics cannot share a linear factor $l$, else $E^+/(0:l)$ would have socle $5$ on $\le 2$ variables, contradicting Proposition~\ref{prop:gor-cubic}(1)).

Viewing $M = (u_i u_j)$ on a basis $\{u_i\}$ of $E_1$ as a symmetric matrix of linear forms on $E_2^*$ with no common kernel (as $E_1 E_{10} = E_{11}$): at $b_+ = 3$, all $2\times 2$ minors vanish, forcing $m \le 1$; at $b_+ = 4$ and $m = 3$, the entries of $\operatorname{adj} M$ span at most $2$ quadrics, which forces a single projective matrix value (diagonalized as $u_i u_j = 0$ for $i \ne j$, $u_i^2 = q$, $q E_1 = 0$, $q^2 = 0$).

Now let $D_{\mathrm{p4}}$ be three times the pole-$4$ residue pairing on $B_{18}$, so Griffiths pole reduction gives $D_{\mathrm{p4}}(F_x h) = \lambda(\partial_x h)$ and $D_{\mathrm{p4}}(R F_R h) = \lambda((R\partial_R + \frac{1}{2})h)$. For homogeneous $g, h \in K$ of total weight $w_0 \le 4$, differentiating along $U$ gives $D_{\mathrm{p4}}(gh\,U B_{12-w_0}) = 0$ and $D_{\mathrm{p4}}(gh\,J_{\log, 18-w_0}) = 0$. If $D_{\mathrm{p4}}(gh\,B_{18-w_0}) \ne 0$, inserting one light factor when $w_0 = 3$ produces an even Gorenstein quotient of socle $7$ or $8$ with $h_3 \le \cod U \le 10$, contradicting Proposition~\ref{prop:gor-cubic}(3). Hence $D_{\mathrm{p4}}(gh\,B_{18-w_0}) = 0$ for all $w_0 \le 4$; at $b_+ = 4$ (where $U = K_6$ and $K_{12} = K_6 B_6$), the same argument gives $D_{\mathrm{p4}}(gh\,B_{12}) \propto \lambda$ at $w_0 = 6$ and $D_{\mathrm{p4}}(gh\,B_{13}) = 0$ at $w_0 = 5$ whenever $m \ge 2$.
\begin{itemize}[leftmargin=1.5em]
\item If $m = 3$ ($b_+ = 4$), write $E^+$ on $(q, R, S, A)$ as $C(q^2, Q, C_3, D_3)$ with $(0:q) = (q)$. Writing $F_x = \sum u_i f_i$ gives $q f_i = 0$ in $E$, so $F_x \equiv l Q \pmod{(K_2)}$ for one linear form $l$, whence $\lambda((\partial_x g) w) = D_{\mathrm{p4}}(g Q l w) = c_g \lambda(lw)$ puts every $\partial_x g$ ($g \in K_2$) in one line, contradicting $xy, xz, x^2 - y^2 \in K_2$.
\item If $m = 2$ ($b_+ = 4$, $K_1 = \langle x \rangle$), lifting the two halved linear relations and the $C(2,2,3,3)$ presentation yields a regular sequence $(x, H_1, H_2, Q_4, C_6, D_6) = K$ (socle $12$), so $F_x \in (x, H_1, H_2, Q_4)$ and $D_{\mathrm{p4}}(x F_x w) = 0$ contradicts $D_{\mathrm{p4}}(x F_x w) = \lambda(w)$.
\item If $m = 0$, every term of $F_x$ has a factor in $K_1$, giving the same contradiction. If $m = 1$ ($K_1 = \langle x, y \rangle$), restrict to $x = y = 0$ with $T_0 = z^2$, writing $F_i = z Q_i(T_0, R, S, A)$ ($i = x,y,z$) and $G_R = R F_R|_{x=y=0}$ (and for $S, A$). Smoothness makes $V(G_R, G_S, G_A) \subset \PP^3$ finite and avoids $Q_x = Q_y = Q_z = 0$; rotating $(x,y)$ so $Q_y$ misses $V(G_R,G_S,G_A,Q_z)$, the nonzero degree-$8$ functional $\mu(p) = D_{\mathrm{p4}}(xzp)$ ($\mu(Q_x p) = \lambda(p)$) is annihilated by a regular sequence of degrees $(2,3,3,3)$ (socle $7 < 8$), a contradiction.
\end{itemize}
This completes the proof of Theorem~\ref{thm:gap1}.

\section{The second gap at codimension 32, quadric uniqueness, and codimensions 33--34}\label{sec:gap2}

We now prove Theorem~\ref{thm:gap2}. All finite Hilbert-function censuses below are verified in the companion script \texttt{anc/verify\_paper\_h1.py} (using both direct and section-reconstruction enumerators at $s = 12, b \in \{5,6\}$), and the arithmetic linkage and height checks are cross-checked in \texttt{SexticSecondGap32.lean}.

\head{Lower socles ($s = 9, 10, 11$)}
For $b = 3$, linking $C(5,5,5)$ gives $(h_3,h_4) \ge (7,9)$ at $s = 9$, $(h_2,h_4,h_5) \ge (6,12,13)$ at $s = 10$, and $h_5 \ge 16$ at $s = 11$ (equality characterizing $C(4,5,5)$). Exhaustive enumeration of positive symmetric triples $(h,B,c)$ obeying~\eqref{eq:rec} and Lemma~\ref{lem:strict} gives $0$ triples for $b \in \{4,5,6\}$ with $h_4 < 9$ or $h_3 \le 7$ at $s = 9$, and $0$ triples with $h_4 < 12$, $h_5 < 13$, or $h_2 < 6$ at $s = 10$; thus these bounds hold for all $b \le 6$.

At $s = 11$ and $b \in \{5,6\}$: if $I_2$ contains a product $uv = 0$ of nonzero linear forms, then $A/(u) \twoheadrightarrow B_v$ gives $h_5 \ge h_4(B_u) + h_5(B_v) \ge 12 + 13 = 25$ and $h_2 \ge 3 + 6 = 9$. (Note that without excluding products, a graded connected sum $C(4,5,5) \# C(4,5,5)$ at $b = 6, s = 11$ has $r_2 = 3$ and $h_2 = 12 < 14 = 2b + 2$, belonging to this product branch with $h_5 = 32 \ge 25$.)

Assume therefore that $I_2$ contains \emph{no product of two nonzero linear forms}. We claim:
\[
(b, r_2 \le) = (5,2) \implies \dim I_2 \le 3,\qquad (6,2) \implies \dim I_2 \le 4,\qquad (6,3) \implies \dim I_2 \le 7,
\]
and consequently $h_2 \ge 2b + 2$ whenever $I_2$ is product-free and $r_2 \le b - 3$. Indeed, let $X \subset V(I_2)$ be an integral component spanning a projective subspace $\PP^N \subset \PP^{b-1}$ of codimension $a = b - 1 - N$. Every linear form in $I(\PP^N)_1$ has at most $b - 1$ linearly independent multiples in $I_2$ modulo $I(\PP^N)_1^2$. On $\PP(I(\PP^N)_1) \times \PP^{b-1}$, the image of the multiplication map (reducible quadrics inside $I(\PP^N)_1 T_1$) has projective dimension $(a - 1) + (b - 1) = a + b - 2$, so a product-free linear subspace of $I(\PP^N)_1 T_1$ has codimension at least $a + b - 1$, leaving dimension at most $a(2b - a + 1)/2 - (a + b - 1)$. Meanwhile, an integral $m$-fold $X$ spanning $\PP^N$ satisfies $h_j(X) \ge \binom{m+j}{m} + (N - m)\binom{m+j-1}{m}$ (summing general hyperplane section bounds down to spanning points), capping $\dim I(X)_2$ on $\PP^N$. At $(b, r_2) \le (5,2)$ ($m \ge 2$, $\PP^N \subset \PP^4$), the sums of kernel and span caps for $N = 2, 3, 4$ are $3 + 0 = 3$, $0 + 1 = 1$, and $0 + 3 = 3$; at $(6,2)$ ($m \ge 3$, $\PP^N \subset \PP^5$), for $N = 3, 4, 5$ they are $4, 1, 3$ (max $4$); at $(6,3)$ ($m \ge 2$, $\PP^N \subset \PP^5$), for $N = 2, 3, 4, 5$ they are $7, 4+1, 3, 6$ (max $7$). Higher heights ($r_2 \ge b - 2$) supply $C(2,2,2,5,5)$ ($b=5$, $h_2 = 12, h_5 = 34$) or $C(2,2,2,2,5,5)$ ($b=6$, $h_2 = 17, h_5 = 46$), or violate $s \le 4b - 3r_2$. Hence any product-free $s = 11$ algebra has $h_2 \ge 2b + 2$ whenever $r_2 \le b - 3$ (and $h_5 \ge 34$ otherwise).

Enumerating $s = 11$ triples with $h_2 \ge 2b + 2$ and $h_5 \le 20$ leaves exactly $9$ triples at $b = 5$ and $1$ at $b = 6$: one per dimension has $(h_2, J_3, J_4) = (14, 1, 1)$ (forcing regular sequences $C(2,3,3,4,5)$ or $C(2,2,2,3,4,5)$ with linkage lower bounds $31$ and $42$), while the other $8$ have $b = 5, h_2 \in \{12,13\}, h_3 \le 17$, and hence $r_2 = 2$ (as $\dim I_2 \in \{2,3\}$ without products has no common factor). If $r_3 \ge 3$, linkage via $C(2,2,3,5,5)$ gives $h_5 \ge 25$. Otherwise $V(I_3)$ contains an integral surface $X \subset \PP^4$. Any non-planar, non-quadric surface in $\PP^4$ has $h_3(X) \ge 19$ (cubic surface in $\PP^3$ has $19$, nondegenerate surface in $\PP^4$ has $\ge 22$), exceeding $h_3 \le 17$. A quadric surface in $\PP^3$ allows at most one quadric inside $\PP^3$ and zero products with the hyperplane equation, contradicting $\dim I_2 \ge 2$. Thus $X$ is a plane; a normal $w \in I(X)_1$ gives $h_2(B_w) = h_3(A) - h_3(A/(w)) \le 17 - 10 = 7 < h_2$, so $A/(w)$ survives to degree $s - 2 = 9$, giving a socle-$9$ quotient and $h_5 \ge h_4(B_w) + 9 \ge 12 + 9 = 21$. Thus every $s = 11, b \in \{5,6\}$ algebra satisfies $h_5 \ge 21$ (and at $b = 6, h_2 \ge 20$, $0$ triples have $h_5 \le 25$, giving $h_5 \ge 26$).

\head{Proof of Theorem~\ref{thm:gap2}(2): $h_6 \ge 33$ for $b \in \{5,6\}$ at $s = 12$}
Suppose $b \in \{5,6\}$ and $h_6 \le 32$. First, $I_2$ is product-free: a product $uv = 0$ (even $u = v$) forces equality in $h_6 \ge h_5(B_u) + h_6(B_v) \ge 16 + 16$, making both $B_u$ and $B_v$ ternary ($h_1(B_u) = h_1(B_v) = 3$) and $h_6(A/(u)) = h_5(B_v) = 16$. Since $b \ge 5$, $\dim(0:v)_1 = b - 3 \ge 2$, so pick $w \in (0:v)_1$ independent of $u$. Because $v \in (0:u)_1 \cap (0:w)_1$, both $B_u$ and $B_w$ have socle $11$, and $h_6(A) = h_5(B_u) + h_5(B_v)$ forces $u A_5 \oplus \dots$ to match $\ker(A_6 \twoheadrightarrow B_{v,5})$; since $w \in (0:v)_1$, $w A_5 \subseteq \ker(A_6 \to B_{v,5}) = u A_5$. Both spaces have dimension $\ge 16$ (by the $s = 11$ lower bound), so $w A_5 = u A_5$ of dimension $16$. By duality in socle $12$, $(0:u)_6 = (0:w)_6$, hence $(0:u)_5 = (0:w)_5$, so $u$ and $w$ induce two invertible linear maps $A_5/(0:u)_5 \to uA_5$ over $\CC$; a complex eigenvalue $\lambda$ yields a nonzero pencil member $w - \lambda u$ with $\dim(w - \lambda u)A_5 < 16$, contradicting the $s = 11$ floor.

Because $I_2$ is product-free and $\cf{6}{2,2,2,2,5,5} = 68$ (while $r_2 = 3$ at $b = 5$ gives $C(2,2,2,5,5)$ of socle $11 < 12$), we obtain $r_2 \le b - 3$ and therefore $h_2 \ge 2b + 2$. Every $0 \ne w \in A_1$ has $h_1(B_w) = b$ (since $I_2$ has no products) and injects on $A_2$ (a nonzero kernel vector in $A_2$ yields a socle-$10$ quotient of $A/(w)$, forcing $h_6 \ge h_5(B_w) + 12 \ge 21 + 12 = 33$). Whenever every $0 \ne w \in U \subset A_1$ injects on $A_i$ ($m = h_i > 0$), the cokernel of $\OO_{\PP(U)}(-1)^m \to \OO_{\PP(U)}^n$ ($n = \dim U A_i$) has Chern class $\binom{n}{n-m+1} H^{n-m+1}$, forcing
\begin{equation}\label{eq:chern-inj}
\dim U A_i \ge h_i + \dim U - 1.
\end{equation}

Filtering the $s = 12$ enumeration by $h_2 \ge 2b + 2$ leaves $2{,}398$ ($b = 5$) and $1{,}403$ ($b = 6$) triples, every one having $c_5 \le 8$. If $c_9 > 0$ (or $c_{10} > 0$), a nonzero dual functional on $(A/(l))_9$ defines a socle-$9$ Gorenstein quotient of $A/(l)$ with $h_4 = h_5 \le c_5 \le 8$, contradicting the $s = 9$ bound $h_4 \ge 9$. Thus $c_9 = c_{10} = 0$, leaving $1{,}297$ ($b = 5$) and $645$ ($b = 6$) triples, all with $h_3 \le 26$ and $h_4 \le 29$.
\begin{itemize}[leftmargin=1.5em]
\item \emph{Height lower bounds $r_3 \ge b - 3$ and $r_4 \ge b - 2$.} Any threefold $Y \subset V(I_3)$ either is linear (a normal $w$ gives $h_2(B_w) \le 26 - 20 = 6 < h_2$, contradicting injectivity on $A_2$) or has $h_3(Y) \ge 30 > 26$. Any surface $X \subset V(I_4)$ not a plane or quadric has $h_4(X) \ge 34 > 29$. A plane normal $w$ gives $h_3(B_w) \le 29 - 15 = 14$, whence $h_2(B_w) = h_2 \ge 12$ leaves only $h_2 = 10$ in the $s = 11$ census ($h_2 \ge 10, h_3 \le 14, h_5 \ge 21$ forces $h_2 = 10$), impossible. For a quadric surface $X \subset V(I_4)$ with $h_4(X) = 25$, the annihilator quotient $A' = A/\Ann(I_X A)$ satisfies $h'_j = h_j - h_{12-j}(X)$ for $j \ge 8$; thus $h'_8 \le 29 - 25 = 4$, whence strict Macaulay/Gotzmann growth forces $h'_{10} \le 2$, contradicting $h'_{10} = h_2 - h_2(X) = h_2 - 9 \ge 3$. Thus $r_3 \ge b - 3$ and $r_4 \ge b - 2$.
\item \emph{Case $b = 5$.} Enumerating all $27$ height triples $(r_2,r_3,r_4)$ with $r_2 \le 2, r_3 \ge 2, r_4 \ge 3$ gives linkage lower bounds $\ge 37$ except for $(0,2,3)$, $(1,2,3)$, and $(2,2,3)$. For $(2,2,3)$ and $(1,2,3)$, the linkage differences are $62 - 30 = 32$ (type $C(2,2,4,5,5)$, $\deg g = 1$) and $86 - 54 = 32$ (type $C(2,3,4,5,5)$, $\deg g = 2$); the omitted quadric in $(2,2,3)$ cannot vanish modulo $(g, q_1, f_4, q_5)$ without producing a product in the quadric pencil, and the omitted cubic in $(1,2,3)$ cannot vanish modulo $(g, q_1, f_4, q_5)$ without producing a linear multiple of $g$ in $I_3$ forcing a linear annihilator. Hence both improve by at least $1$ to $h_6 \ge 33$. For $(0,2,3)$, every triple with $h_3 > 25$ is $(h_3,h_4,h_5,h_6) = (26,29,31,32)$ with $J_4 = 1$, forcing $r_4 \ge 4$. At $h_3 \le 25$, an integral surface $X \subset V(I_3) \subset \PP^4$ cannot be a plane (for its two normals $U$, $h_3(X) = 10$ gives $\dim U A_2 = h_3 - h_3(A/U) \le 25 - 10 = 15$, whereas $r_2 = 0$ gives $h_2 = 15$, so~\eqref{eq:chern-inj} forces $\dim U A_2 \ge 15 + 2 - 1 = 16 > 15$) and cannot be a nonlinear surface in a hyperplane ($h_2(B_w) \le 25 - 16 = 9 < 15$). Thus $X$ spans $\PP^4$; set $a = h_2(X) \ge 12$ and $A' = A/\Ann(I_X A)$ ($h'_j = h_j - h_{12-j}(X)$ for $j \ge 9$). An integral spanning curve section contributes at least $10$ cubics, so $h_3(X) \ge a + 10$. If $a < 15$, then $h'_9 \le 25 - (a + 10) = 15 - a = h_2 - a = h'_{10}$, contradicting strict growth from degree $9$ to $10$ ($V(I_5) = \varnothing$). If $a = 15$, then $\deg X \ge 4$: a degree-$3$ spanning surface in $\PP^4$ has a twisted cubic hyperplane section with $h^0(\OO_C(1)) = 4$, whence $h^0(\OO_X(1)) \le 5$, making $X$ linearly normal with $H^1(\II_X(1)) = 0$, so the $3$ quadrics on $C$ lift to $X$, contradicting $a = 15$ ($\dim I(X)_2 = 0$). For $\deg X \ge 4$, four spanning points of a plane section impose $4$ conditions on quadrics, giving $h_3(X) \ge 15 + (4 + 4 + 4) = 27 > 25$, impossible.
\item \emph{Case $b = 6, r_3 = 3$.} An integral spanning surface in $\PP^5$ needs $h_3(X) \ge 28 > 26$, and a nonlinear surface in a proper span gives $h_2(B_w) \le 26 - 16 = 10 < 14$. Hence $V(I_3)$ contains a plane; its three normals $U$ satisfy $\dim U A_2 \ge h_2 + 2$ by~\eqref{eq:chern-inj}, so $h_3 \ge h_3(\PP^2) + \dim U A_2 \ge 10 + (h_2 + 2) = h_2 + 12$. In the $b = 6$ census, only $(h_2, h_3, h_4, h_5, h_6) = (14, 26, 29, 31, 32)$ survives, where $\dim I_2 = 7$ and $J_4 = 1$ force height increments to $C(2,2,2,4,4,5)$ with linkage lower bound $54$.
\item \emph{Case $b = 6, r_3 \ge 4$.} Enumerating the $24$ height triples yields bounds $\ge 50$ except $(0,4,4)$, $(0,4,5)$, $(1,4,4)$, and $(2,4,4)$. The first three have $h_2 \ge 20$, leaving $11$ census rows: $7$ violate $h_3 \ge h_2 + 5$ (from~\eqref{eq:chern-inj} on $A_2$ with $\dim U = 6$), and the remaining $4$ satisfy $h_4 - h_3 \le 4$, so~\eqref{eq:chern-inj} on $A_3$ fails and some $0 \ne w \in A_1$ has a kernel on $A_3$, yielding a socle-$9$ quotient of $A/(w)$ and $h_6 \ge h_5(B_w) + 7 \ge 26 + 7 = 33$ (using $h_2(B_w) = h_2 \ge 20$).
\item \emph{The quadric pencil $(2,4,4)$.} Link $C = C(2,2,3,3,5,5)$ ($\sigma = 14$, $\deg g = 2$) by $g$. If $\htop(q_1, q_2, g) = 3$, replacing a cubic by $g$ gives $h_6 \ge \cf{8}{2,2,3,3,5,5} - \cf{8}{2,2,2,3,5,5} = 132 - 82 = 50$. Otherwise $g$ vanishes on a threefold component of $V(q_1, q_2) \subset \PP^5$: a degree-$4$ component puts $g \in (q_1,q_2)$ by unmixedness (contradicting $g \ne 0$ in $C$); a degree-$2$ component is a quadric in a hyperplane (forcing a reducible quadric in $(q_1,q_2)$, impossible). Thus $V(q_1,q_2)$ splits into a $\PP^3 = V(u,v)$ and a residual degree-$3$ threefold: writing $q_i = u a_i + v b_i$ and $\Delta = a_1 b_2 - a_2 b_1$, vanishing of $\Delta|_{u=v=0}$ would yield a reducible quadric in the pencil. Hence $(q_1, q_2, \Delta)$ are the height-$2$ maximal minors of $\bigl(\begin{smallmatrix} v & a_1 & a_2 \\ -u & b_1 & b_2 \end{smallmatrix}\bigr)$, defining a Cohen--Macaulay cubic scroll with Eagon--Northcott resolution~\cite{EN} and Hilbert series $(1+2t)/(1-t)^4$. Here $g$ is regular on the cubic scroll (since $g \equiv c\Delta \pmod{(q_1,q_2)}$ gives $u g, v g \in (q_1,q_2)$, forcing linear annihilators $u, v \in I_1 = 0$). In $C/(g)$, the short exact sequence of multiplication by $\Delta$ has kernel a quotient of $(S/(u,v,f_3,f'_3,q_5,q'_5))(-2) = C(3,3,5,5)(-2)$ and cokernel $S/(q_1,q_2,\Delta,g,f_3,f'_3,q_5,q'_5)$. On the degree-$3$ scroll cut by $g$, one general cubic is regular (two quintics cannot cut dimension $3$ to zero), completing by two quintics to a regular sequence of degrees $(2,3,5,5)$ on the scroll. Therefore
\[
h_6 \ge \cf{8}{2,2,3,3,5,5} - \cf{6}{3,3,5,5} - [t^8](1+2t)P_{2,3,5,5} = 132 - 37 - 57 = 38.
\]
\end{itemize}
This proves Theorem~\ref{thm:gap2}(2).

\head{Four variables at $h_6 \le 35$ and uniqueness of $M_{(1,1,2)}$}
At $b = 4$, an initial cubic gives $h_6 \ge 37$. For an initial quartic $f$, link $C(4,5,5,5)$ by a cubic $g_3$ (adding multiples of $f$ to the quintics so $g_3$ is regular with them); then $Q = C(3,5,5,5)/(0:f)$ has socle $10$, $h_2(Q) = 10$, and $h_6 = 19 + h_5(Q)$. The $s = 10$ sieve at $h_5(Q) \le 16$ leaves only $2$ triples beginning $(1,4,10,13,15,16)$: one has $J_3 = J_4 = 1$ (forcing $C(3,3,4,5)$, giving $h_5(Q) \ge 22$), and the other has $(c_4, c_7) = (3, 1)$, impossible for a socle-$7$ quotient (giving $h_6 \ge 36$). Finally, $h_4 = 35$ leaves $0$ triples at $h_6 \le 36$. Thus every $b = 4$ algebra with $h_6 \le 35$ has an initial quadric $q$, and linking $C(2,5,5,5)$ by a linear form $\ell$ (with $D = C(2,5,5)/(0:f)$ of socle $4$ or zero) gives $h_j = \cf{j}{2,4,5,5} + d_{j-4}$ with $d_2 \le 5$, where $h_6 = 32$ forces $D = 0$, i.e.\ $A = C(2,4,5,5)$.

Now let $Z \subset \mathcal{M}$ be a marked Hodge component of codimension $32$. By Theorem~\ref{thm:gap2}(1)--(2), generically $b = 4$, $h_6 = 32$, and $A \simeq C(2,4,5,5)$, so the entire Hilbert function $(h_0,\dots,h_{12})$ is locally constant on a smooth dense open $U \subset Z$. Because the residue multiplication maps $S_j \to \Hom(R_{12-j}, R_{12})$ have constant rank on $U$, the annihilator ideals $I_j \subset S_j \otimes \OO_U$ form holomorphic subbundles, admitting local minimal generators $p_1,\dots,p_6$ of degrees $d_i = (1,1,2,4,5,5)$. For $H \in I_6 = T_{[Y]} U$, differentiating a local section through $p \in I$ along $H$ modulo $I$ gives a well-defined $S$-linear map $\phi_H : I \to A$, symmetric on $I_6 \times I_6$ by equality of mixed second derivatives of a local parametrization modulo its tangent space. For $a \in S_{6 - d_j}$ and $b_0 \in S_{6 - d_i}$, symmetry reads
\[
b_0\,\phi_{p_j a}(p_i) = a\,\phi_{p_i b_0}(p_j) \qquad \text{in } A_6.
\]
Pairing with $z \in S_6$ into the socle allows interchanging linear factors of $b_0$ with $z$ (on the left) and $a$ with $z$ (on the right), generating all permutations of linear factors and descending to a functional on $S_{18 - d_i - d_j}$ vanishing on $I$ (as every generator of $I$ fits inside $z \in S_6$). By Gorenstein duality it is represented by $\eta_{ij} \in A_{d_i + d_j - 6}$ (zero in negative degree), and perfect pairing gives $\phi_{p_j a}(p_i) = a \eta_{ij}$.

Differentiating $\nabla F = \sum_{i=1}^6 v_i p_i$ (with $\deg v_i = 5 - d_i$) along $H = p_j a$ modulo $I$ gives $a \nabla p_j = \nabla H = \sum_i v_i \phi_{p_j a}(p_i) = a \sum_i v_i \eta_{ij}$ in $A_5^{\oplus 6}$; since $S_{6-d_j} S_7 = S_{13-d_j}$, perfect pairing cancels $a$ to yield
\[
\nabla p_j = \sum_{i=1}^6 v_i \eta_{ij} \qquad \text{in } A_{d_j - 1}^{\oplus 6}.
\]
For the two linear generators $p_1, p_2$, only the two constant vectors $v_5, v_6$ contribute (as $\eta_{i,1} = 0$ for $d_i < 5$), so $v_5, v_6$ span the two normal gradients to $W = V(I_1) \cong \PP^3$. Projecting onto $W$ for $p_3 = q$ kills $v_5, v_6$ and retains only the quartic term $p_4 = r$, giving $\nabla_W q = c\, v_r|_W$ ($c \ne 0$ as $q|_W \ne 0$) and $\nabla(F|_W) = q|_W v_q|_W + c^{-1} r|_W \nabla_W q$. By Euler's identity, $q|_W$ divides $F|_W$, proving scheme containment of the quadric $V(I_1, q)$ in $Y$ even when $q|_W$ is singular.

If $V(I_1, q)$ were a double plane in $W$ (a Ferrand double structure~\cite{Fer} on $\Pi \subset \PP^5$ defined by an exact sequence $\OO_\Pi(-1)^3 \twoheadrightarrow \OO_\Pi(d-1)$ with $d \ge 0$), smoothness of $Y$ along $\Pi$ would force the normal gradient $(g_1,g_2,g_3) \in H^0(\Pi, \OO_\Pi(5)^3)$ to yield a nowhere-vanishing section of the rank-$2$ vector bundle $E = \ker(\OO_\Pi(5)^3 \to \OO_\Pi(5+d))$. However,
\[
\deg c_2(E) = 75 - 15(5+d) + (5+d)^2 = 19 + (d-2)(d-3) \ge 19 > 0,
\]
so every global section of $E$ vanishes at some point of $\Pi$, forcing $Y$ to be singular. Hence $Z$ coincides with the irreducible quadric locus $M_{(1,1,2)}$ of codimension $49 - 17 = 32$ (dimension $394$), which equals $M_{(1,1,4)}$ by residual intersection. This proves Theorem~\ref{thm:gap2}(3).

\head{Proof of Theorem~\ref{thm:gap2}(4) (Exclusion of codimensions $33$ and $34$ for $b \in \{3,4\}$)}
Suppose $Z \subset \mathcal{M}$ is a marked component of codimension $33$ or $34$ with generic $b \in \{3,4\}$.

\emph{Case $b = 3$ (pure sixth powers).} By the ternary incidence count in Section~\ref{sec:gap1}, non-containment with derivative rank $r \in \{1,2,3\}$ has moduli codimension at least $34, 46, 45$, so codimension $\le 34$ forces equality at $r = 1$: the restriction of $F$ to $\Pi = V(N)$ ($N = I_1$) is a pure sixth power, and by dimension equality the graph of the annihilator plane fills the smooth rank-$1$ incidence locally. Fixing $N$ and varying $(N^2)_6$ freely, differentiating $\lambda(N_{12}) = 0$ shows that the pole-$4$ period functional $T'$ on $S_{18}$ vanishes on $(N^3)_{18}$. Griffiths pole reduction~\cite{Gri} gives $3T'(F_i B) = \lambda(\partial_i B)$ for all $B \in S_{13}$. Choosing $B \in N^2$ kills $(N^2)_{18}$ too, since the restricted partials generate degree $16$ on $\Pi$ (socle $12$). Because their rank $3$ includes one tangential direction, choose $D F \in N$ with $D z = 1$ for some $z \in N_1$; then $0 = 3 T'(z P \cdot DF) = \lambda(P)$ for every $P \in S_{12}$, contradicting $\lambda \ne 0$.

\emph{Case $b = 4$.} Write $I_1 = \langle u_0, v_0 \rangle$, $F = F_0 + u_0 G + v_0 H \pmod{(u_0, v_0)^2}$, $T_q = \CC[x,y,s_0,t_0]/(q)$ ($\dim (T_q)_j = (j+1)^2$), $W = \langle \partial_i F_0 \rangle \subset V = I_5 \bmod q$ ($r = \dim W$). For quadric rank $R \in \{4,3,2,1\}$, the parameter space of $(I_1, [q])$ has dimension $N_R = 17 - \binom{5-R}{2} = 17, 16, 14, 11$. For $k$ derivative directions inside $T_q$, classify their span up to $\operatorname{Aut}(q)$ by intersection dimension $j$ with the radical of $q$, $t' = k - j$, and isotropic nullity $z$ on the projection ($0 \le j \le \min(k, 4-R)$, $0 \le z \le \min(t', R-t')$), giving orbit dimension $d_{\mathrm{orb}} = k(4-R-j) + t'(R-t') - \binom{z+1}{2}$. For each orbit representative, compute the rank of $\psi_k : S_6 \to (T_q)_5^{\oplus k}$ (partial derivatives along the $k$ chosen directions, modulo $q S_3$). Table~\ref{tab:orbits} records the exact ranks verified over $\QQ$, $\FF_{1009}$, and $\FF_{2017}$ in increasing lexicographic order of $(j, z)$ (for $k = 1$, every orbit has rank $36$).

\begin{table}[ht]
\centering
\caption{Exact ranks of the $k$-direction derivative map $\psi_k : S_6 \to (T_q)_5^{\oplus k}$ across quadric ranks $R \in \{4,3,2,1\}$, ordered lexicographically by radical intersection $j$ and isotropic nullity $z$.}
\label{tab:orbits}
\small
\begin{tabular}{@{}lllll@{}}
\toprule
$k$ & $R = 4$ & $R = 3$ & $R = 2$ & $R = 1$ \\
\midrule
$2$ & $67,67,67$ & $67,67,63,63$ & $67,63,57,47$ & $57,47$ \\
$3$ & $73,73$ & $73,73,73$ & $73,72,63$ & $63,49$ \\
$4$ & $74$ & $74$ & $74$ & $64$ \\
\bottomrule
\end{tabular}
\end{table}

We separate the cases $h_6 = 32$ and $h_6 \in \{33, 34\}$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item \emph{Tangent codimension $h_6 = 32$ (hence $A = C(2,4,5,5)$, $\dim V = 6$).} Let $g$ be the regular quartic generator, $U_g = g (T_q)_1$, and $m = \dim((W + U_g)/U_g) \le 2$. At $m = 2$, one derivative in $U_g$ and both normals in $W + U_g$ yield codimension $\ge 32 - 3 + 60 - 24 - 17 = 48$. At $m = 1$, three derivatives in $U_g$ and dependent normals modulo $W + U_g$ yield $\rk(\psi_3) - d_{\mathrm{orb}} - N_R - 12 - 24 + 30 \ge 43$ except on the last orbit ($q = x^2$), where dual Macaulay growth bounds the freedom by $M_5(3) + M_4(1) = 4$, giving codimension $\ge 49 - 4 - 24 + 30 - 11 = 40$. At $m = 0$ with $F_0 \notin (q)$, Euler gives $F_0 = g P \ne 0$ modulo $q$; on the smooth locus $P\,dg = 0 \pmod{g}$, so $[P]$ determines finitely many $[g]$, bounding the total parameter count and yielding codimension $\ge 39$ ($R \in \{4,3\}$), $\ge 37$ ($q = xy$), and $\ge 39$ ($q = x^2$). Finally, when $F_0 = q K$ is contained in $Y$, smooth quadrics lie in $M_{(1,1,2)}$ (codimension $32$), cones ($R = 3$, incidence codimension $49 - 16 = 33$) satisfy $K(T_q)_8 \subset I$ so $K \in I$, identifying the ordinary quadric class whose marked branch deforms off the cone to fill $M_{(1,1,2)}$ (not a separate component of codimension $33$), and pairs of planes ($R = 2$) have incidence codimension $49 - 14 = 35$.
\item \emph{Tangent codimension $h_6 \in \{33, 34\}$ (hence $\dim V = 5, 4$ and $\dim (T_q)_1 V \le 16, 15$).} For $r = 0, 1$, the orbit table costs at least $53, 38$. For $r = 2$, every orbit costs $\ge 41$ except the final orbits at $R = 2, 1$ (costs $33, 34$), where dependent normals modulo $W$ add $33$, and an independent syzygy $L G + M H \in (T_q)_1 W$ costs at least $21 - 8 - 7 = 6$; smoothness makes a regular triple represent $\lambda$ by a linear multiplier, so reducing $q = xy$ ($F_0 = xyK + a_0 x^6 + b_0 y^6$) or $q = x^2$ ($F_0 = x^2 C + a_0 y^6 + b_0 xy^5$) forces an extra $12$ or $14$ conditions unless contained. For $\dim V = 4$, $r = 3, 4$ cost $\ge 33 + 32 - 17 = 48$ and $64 - 17 = 47$. For $\dim V = 5, r = 3$, put $w = \dim (T_q)_1 W$ and $E_{\mathrm{syz}} = \{(L,M) : LG + MH \in (T_q)_1 W\}$ ($\dim E_{\mathrm{syz}} \ge w - 8$): a regular coefficient or two distinct factor directions give multiplication rank $\ge 36$, adding $36 - w - 7 + \max(0, w - 9) \ge 20$; a single factor direction forces $w \le 10$ (adding $2(21-10) = 22$ if $\dim E_{\mathrm{syz}} = 2$, or $33 + 21 - 4 - 1 - 14 = 35$ if $\dim E_{\mathrm{syz}} = 1$); and $E_{\mathrm{syz}} = 0$ forces $W \subset g (T_q)_1$ with $g$ regular, already treated. For $\dim V = 5, r = 4$, normals cost $31$: if $\dim (T_q)_1 W = 16$, choosing $V$ and normals costs $72 - 10 - 10 - 17 = 35$; otherwise a nonzero linear vector field $D_0$ kills $F_0$ modulo $q$, and transverse-order filtration on the dual cokernel gives rank $\ge 36$ (cost $\ge 36 - 15 + 31 - 17 = 35$), while failure forces $D_0 = \alpha\,\mathrm{Euler} + x\partial_v$, costing $\ge 28 + 31 - 14$ or $21 - 3 + 31 - 14 = 35$.
\end{enumerate}
Thus no marked component of codimension $33$ or $34$ has generic $b \in \{3,4\}$. This completes Theorem~\ref{thm:gap2}.

\section{The smooth 391-dimensional line-pair component}\label{sec:linepair}

\begin{proof}[Proof of Theorem~\ref{thm:linepair}]
Let $F = xyK + u_0 G + v_0 H \pmod{(u_0, v_0)^2}$ define a smooth sextic containing the two planes $\Pi_1 = V(u_0, v_0, x)$ and $\Pi_2 = V(u_0, v_0, y)$ meeting along $L = V(u_0, v_0, x, y)$. Set $D = \CC[s_0, t_0]/(G|_L, H|_L)$ and $k = K|_L$. Smoothness makes $(G|_L, H|_L)$ a binary regular sequence of type $C(5,5)$ (socle degree $8$). The apolar algebras $P_1, P_2$ of $[\Pi_1]_{\mathrm{prim}}, [\Pi_2]_{\mathrm{prim}}$ have normal equations $(G, H, yK)$ and $(G, H, xK)$. Modulo $(u_0, v_0, xy, G, H)$, the quartic $K$ is regular, so killing $xK, yK$ gives Hilbert series $P_{2,4,5,5} + t^4 P_{5,5} = 2 P_{5,5,5} - P_{5,5}$, identifying the joint image with the fiber product $B = P_1 \times_D P_2$.

In $P_1$ (respectively $P_2$), the annihilator of $y$ (respectively $x$) is $KD$ by cancellation modulo $(G, H)$, pairing perfectly with $D$ by restriction. Because $[\Pi_1] + [\Pi_2]$ is the quadric class in $V(u_0, v_0)$, which kills $K$, the two trace scalars on $KD$ are opposite. Dualizing the fiber-product matching for the integral difference $\gamma_{\mathrm{diff}} = [\Pi_1] - [\Pi_2]$, the perpendicular to $B_{12-j}$ consists precisely of pairs $(Kd, -Kd)$ ($d \in D_{j-4}$) whose restrictions agree on $D$, i.e.\ satisfy $2kd = 0$ in $D_j$. Subtracting the kernel dimension yields~\eqref{eq:linepair}:
\[
h_j(\gamma_{\mathrm{diff}}) = \cf{j}{2,4,5,5} + \rk\bigl(k : D_{j-4} \to D_j\bigr) \qquad (0 \le j \le 12).
\]
Choosing $G = s_0^5$, $H = t_0^5$, $K = x^4 + y^4 + k$ with general additions in $(u_0, v_0)^2$ yields smooth sextics (by Bertini outside $u_0 = v_0 = 0$, and squarefreeness of the binary form on $s_0 = t_0 = 0$) realizing all four rank profiles in Table~\ref{tab:linepair} (verified by direct catalecticants and multiplication ranks in \texttt{anc/verify\_paper\_h1.py}).

\begin{table}[ht]
\centering
\caption{Exact apolar Hilbert profiles of $\gamma_{\mathrm{diff}} = [\Pi_1] - [\Pi_2]$ on the line-pair family $M_{\Pi_1 \cap \Pi_2 = L}$.}
\label{tab:linepair}
\small
\begin{tabular}{@{}lcccc@{}}
\toprule
Binary quartic $k = K|_L$ & $0$ & $s_0^4$ & $s_0^3 t_0$ & $s_0^2 t_0^2$ \\
\midrule
Ranks of $k : D_{j-4} \to D_j$ ($j = 4,5,6$) & $(0,0,0)$ & $(1,1,1)$ & $(1,2,2)$ & $(1,2,3)$ \\
$(h_4, h_5, h_6)$ for $[\Pi_1] - [\Pi_2]$ & $(24,30,32)$ & $(25,31,33)$ & $(25,32,34)$ & $(25,32,35)$ \\
\bottomrule
\end{tabular}
\end{table}

Maximal rank $(1,2,3)$ is Zariski open, so generically $h_6(\gamma_{\mathrm{diff}}) = 35$. This matches the incidence codimension $(2 \cdot 28 - 7) - (8 + 6) = 35$ (dimension $426 - 35 = 391$). The unordered incidence of pairs $\{\Pi_1, \Pi_2\}$ meeting along a line is smooth and irreducible (excluding double planes by the Ferrand bound); plane rigidity makes the ordered incidence differential injective (hence the morphism is finite and unramified at general points), and equality of component codimension $35$ with $h_6(\gamma_{\mathrm{diff}}) = 35$ proves that the general marked germ is smooth and reduced. (Compare Kloosterman~\cite[Theorem~4.10]{Klo}, who proved general smoothness and reducedness for linear subspaces intersecting in codimension $1$; our formula~\eqref{eq:linepair} further exhibits the four-profile stratification $h_6 \in \{32,33,34,35\}$ across a single family.)
\end{proof}

\begin{rem}[Six-plane rational $b = 3$ example, cubic surfaces, and point/skew pairs]\label{rem:sixplanes}
Taking $F = \prod_{a=1}^6 (x - a y) + u_0 s_0^5 + v_0 t_0^5 \pmod{(u_0, v_0)^2}$ and forming the rational primitive class $\sum_{a=1}^6 (-720/a)[\Pi_a] + 294 H^2$ (note $\sum_{a=1}^6 (-720/a) = -1764 = -6 \cdot 294$) yields by Vandermonde/Lagrange interpolation a rational algebraic class with apolar ideal $(u_0, v_0, x, y^5, s_0^5, t_0^5)$ ($b = 3, h_6 = 19$) whose candidate plane $V(u_0, v_0, x)$ is not contained in $Y$. Separately, smooth cubic surfaces $M_{(1,1,3)}$ give a marked component of codimension $64 - 27 = 37$ (dimension $389$). For two planes meeting at a point or skew, the fiber-product quotients $2P_{5,5,5} - P_5$ and $2P_{5,5,5} - 1$ agree with the apolar Hilbert function through degree $6$ (since the common quotients $\CC[t]/(t^5)$ and $\CC$ vanish in complementary degrees), both giving $h_6 = 38$, matching incidence codimensions $55 - 17 = 38$ and $56 - 18 = 38$ (dimension $388$).
\end{rem}

\section{Explicit algebraic cycles and minimal degree-36 field on Long's curve}\label{sec:long}

We now prove Theorem~\ref{thm:long}. Retain $u = \exp(2\pi i/12)$ ($u^4 - u^2 + 1 = 0$), $i = u^3$, $\zeta = u^4$, and Long's curve~\eqref{eq:longcurve} over $\QQ(s)$ marked at $s_0 = -i$. In the Fermat Jacobian ring $R_0 = \CC[x_0,\dots,x_5]/(x_0^5,\dots,x_5^5)$, write $\tau$ for the coefficient of $\prod_{j=0}^5 x_j^4$. For a plane $\Pi_P$ defined by three disjoint pairs $x_\alpha = u^f x_\beta$ ($f$ odd), its normalized primitive residue polynomial~\cite{Long,Vil} is
\begin{equation}\label{eq:planepoly}
\mathcal{L}(P) = \epsilon_P \prod_{(\alpha,\beta,f) \in P} \sum_{\ell=0}^4 u^{f(\ell+1)} x_\alpha^{4-\ell} x_\beta^\ell,
\end{equation}
where $\epsilon_P$ is the permutation sign of the six ordered indices. The primitive intersection pairing is $-\tau(P_1 P_2)/6$.

\head{Standalone definition of $G_b$}
For a permutation word $\pi = (\pi_0,\dots,\pi_5)$ set $y_j = x_{\pi_j}$. A plane label $C_\pi^{abc}$ denotes $\mathcal{L}(P)$ on the consecutive pairs $(y_{2r}, y_{2r+1})$ with odd exponents $2a+1, 2b+1, 2c+1$. Setting $\lambda^3 = 2$ and $D_{\mathrm{cub}}(x,y,z) = x(x^2 + \lambda yz)(y^3 - z^3)$, a cubic label $T_\pi^{ab}$ denotes
\[
3i\lambda^2 u^{2(a+b)} D_{\mathrm{cub}}(y_0, y_1, u^{2a} y_2)\, D_{\mathrm{cub}}(y_3, y_4, u^{2b} y_5).
\]
The marked Fermat class $G_b$ of Long~\cite[\S 2]{Long} is the signed sum $P_G = P(G_b)$ of the $38$ labels ($5$ cubic $T$-terms and $33$ plane $C$-terms) printed explicitly in Appendix~\ref{app:data}. Expanding in $\ZZ[\lambda, u]/(\lambda^3 - 2, u^4 - u^2 + 1)$ cancels both $\lambda$ and $\lambda^2$ identically across all $1{,}751$ monomials of $R_{0,12}$, leaving $P_G$ with $367$ nonzero monomials and $\tau(P_G^2) = -1305$ (primitive self-intersection $435/2$).

\head{Two algebraic roots and explicit relative cycles}
For $j \in \{2,3\}$, set $V = x_j^3$ and $U = x_{5-j}^3$. Substituting $V = v Z$ into the mixed-cube part of $F_s$ completes the square to $(U + (a_s v + b_s)Z)^2 + [1 + 2b_s v + v^2 - (a_s v + b_s)^2] Z^2$, with exact factorization
\begin{equation}\label{eq:tworoots}
1 + 2b_s v + v^2 - (a_s v + b_s)^2 = (1 - a_s^2)(v + s)(v - \rho),\qquad \rho = \frac{s(s^2-1)}{3s^2+1}.
\end{equation}
At $v = -s$, the shift $a_s v + b_s$ vanishes identically, splitting three binary sextics into linear factors. Order $648$ moving planes $L_k$ ($0 \le k \le 647$) lexicographically by $j \in (2,3)$, $e \in (1,5,9)$, $t \in (0,1,2)$ (setting $(\alpha_t, \beta_t, \gamma_t) = (0,1,5), (1,5,0), (5,0,1)$), and $m, n \in (1,3,5,7,9,11)$:
\begin{equation}\label{eq:movingplanes}
L_k : \quad x_{\alpha_t} = u^m x_{\beta_t},\qquad x_j = u^{e-9} r x_4,\qquad x_{5-j} = u^n x_{\gamma_t} \qquad (r^3 = -s).
\end{equation}
At the second root $v = \rho$, the shift is $a_s \rho + b_s = 2s(s^2+1)/(3s^2+1)$. For $j \in \{2,3\}$ and $e \in \{3,7\}$, define the degree-$9$ complete intersection $D_{j,e}$ of type $(1,3,3)$:
\begin{equation}\label{eq:deg9ci}
D_{j,e} : \quad x_0^3 = i x_1^3,\qquad x_j = u^{e-3} h x_4,\qquad x_{5-j}^3 + (a_s \rho + b_s) x_4^3 = i x_5^3 \qquad (h^3 = \rho).
\end{equation}
Eliminating $x_j$, the two cubics are monic in $x_0$ and $x_{5-j}$ over the polynomial ring in $(x_1, x_4, x_5)$, so the coordinate cone is free of rank $9$, proving flatness across the smooth base including $s = -i$ (where $a_s \rho + b_s = 0$ and each $D_{j,e}$ splits into $9$ reduced planes).

Let $c_k \in \{-3,\dots,6\}$ be the $138$ nonzero integer plane weights printed in Appendix~\ref{app:data} (sum $171$). Together with the four degree-$9$ surfaces (weighted degree $9(1+2+1+2) = 54$), the numerator degree is $225$, the divided degree is $75$, and subtracting $\frac{25}{2}H^2$ ($H^4 = 6$) makes the cycle primitive:
\[
\mathcal{Z} = \frac{1}{3}\left(\sum_{k=0}^{647} c_k [L_k] + \sum_{j=2,3}\bigl([D_{j,3}] + 2[D_{j,7}]\bigr)\right) - \frac{25}{2} H^2 \in \CH^2(Y_K)_{\QQ}.
\]
Write $A_{\mathrm{pl}}$ and $B_{\mathrm{ci}}$ for the divided specialization polynomials at $s = -i$ of the plane sum and four-surface sum. Exact characteristic-zero expansion in $\ZZ[u]$ verifies $A_{\mathrm{pl}} + B_{\mathrm{ci}} = P_G$ across all $1{,}751$ monomials of $R_{0,12}$ ($B_{\mathrm{ci}}$ is supported on the $8$ monomials $(2,2,k,2,4-k,2)$ for $k \in \{0,1,3,4\}$ and their $x_2 \leftrightarrow x_3$ swaps). Because the cycle class of a flat relative cycle is horizontal in a smooth proper family, $\mathcal{Z}$ represents the parallel transport of $G_b$ at all smooth parameters on the connected cover.

\head{Monodromy, orthogonal sectors, and sharp degree-$36$ minimal field}
Any singular point of $F_s = 0$ at finite $s$ satisfies $x_0 = x_1 = x_5 = 0$ and gives a singular principal minor of the ternary quadratic form in $(X,Y,Z)$; its minors are $1 - a_s^2 = (s^2-1)(3s^2+1)/(4s^4)$ and $1 - b_s^2 = \det = -(s^2-1)^2/(4s^2)$, leaving the smooth base $\PP^1_s \setminus \{0, \infty, \pm 1, \pm i/\sqrt{3}\}$. The valuation pairs $(\operatorname{ord}(-s), \operatorname{ord}(\rho)) \bmod 3$ at these six points are $(1,1)$, $(2,2)$, $(0,1)$, $(0,1)$, $(0,2)$, and $(0,2)$, summing to $(0,0)$ and spanning $\FF_3^2$. Hence $K / \QQ(u)(s)$ is a connected $C_3 \times C_3$ Kummer cover of degree $9$ with $6 \times 3$ branch points of index $3$; Riemann--Hurwitz gives $2g - 2 = -18 + 36 = 18$, so $g = 10$. The exact constant field is $\QQ(u)$ of degree $4$, making $K/\QQ(s)$ Galois of degree $36$ with $\Gal(K/\QQ(s)) = C_3^2 \rtimes (\ZZ/12\ZZ)^\times$ generated by $\sigma_{d,p,q} : (u, r, h) \mapsto (u^d, \zeta^p r, \zeta^q h)$ ($d \in \{1,5,7,11\}$, $p, q \in \{0,1,2\}$).

Applying $\sigma_{d,p,q}$ to~\eqref{eq:movingplanes}--\eqref{eq:deg9ci} before specializing at $r(-i) = -i, h(-i) = i$ yields the coefficient action
\[
P^{d,p,q}_m = u^{3(1-d)(m_4+1)} \bigl(\zeta^{p(m_4+1)} \sigma_d((A_{\mathrm{pl}})_m) + \zeta^{q(m_4+1)} \sigma_d((B_{\mathrm{ci}})_m)\bigr),
\]
verified directly for all $36$ group elements. Splitting $A_{\mathrm{pl}} = A_0 + A_1$ according as $m_4 = 2$ or $m_4 \ne 2$ decomposes $G_b$ into three mutually orthogonal rational Betti summands $A_0, A_1, B_{\mathrm{ci}}$ with supports $75, 292, 8$ and primitive self-intersections $127/2, 118, 36$ (sum $435/2$). Note that the planes $L_k$ involve $r$ but not $h$, so their specializations are invariant under $h \mapsto \zeta h$, whereas $B_{\mathrm{ci}}$ is nonzero and lies strictly in the nontrivial $q$-isotypic eigenspace ($B_{\mathrm{ci}} \perp A_{\mathrm{pl}}$, $B_{\mathrm{ci}}^2 = 36$); this monodromy decomposition proves that the second-root cycles $D_{j,e}$ are strictly indispensable. For $d = 1$, the doubled geometric Gram entries are $2(G_{0,0}, G_{p,q}) = 127 + (236 \text{ if } p = 0 \text{ else } -118) + (72 \text{ if } q = 0 \text{ else } -36)$, yielding a faithful $9$-element orbit spanning a $5$-dimensional rational space.

Table~\ref{tab:deg36} lists all $36$ doubled primitive pairings $2(\mathcal{Z}, \sigma_{d,p,q}\mathcal{Z})$, verified both by residue multiplication ($-\tau(P_G P^{d,p,q})/3$) and independently by plane-incidence circuit counting (ordinary intersections $0, 1, -4, 21$ for affine intersection dimensions $0, 1, 2, 3$~\cite{MV}).

\begin{table}[ht]
\centering
\caption{Exact doubled primitive intersection pairings $2(\mathcal{Z}, \sigma_{d,p,q}\mathcal{Z})$ over all $36$ elements of $\Gal(K/\QQ(s))$. The unique entry equal to $435$ is the identity $(1,0,0)$.}
\label{tab:deg36}
\small
\begin{tabular}{@{}crrrrrrrrr@{}}
\toprule
& \multicolumn{3}{c}{$p = 0$ ($q = 0,1,2$)} & \multicolumn{3}{c}{$p = 1$ ($q = 0,1,2$)} & \multicolumn{3}{c}{$p = 2$ ($q = 0,1,2$)} \\
\cmidrule(lr){2-4} \cmidrule(lr){5-7} \cmidrule(l){8-10}
$d$ & $q=0$ & $q=1$ & $q=2$ & $q=0$ & $q=1$ & $q=2$ & $q=0$ & $q=1$ & $q=2$ \\
\midrule
$1$  & $\mathbf{435}$ & $327$ & $327$ & $81$ & $-27$ & $-27$ & $81$ & $-27$ & $-27$ \\
$5$  & $-55$ & $53$ & $53$ & $-55$ & $53$ & $53$ & $5$ & $113$ & $113$ \\
$7$  & $3$ & $-105$ & $-105$ & $73$ & $-35$ & $-35$ & $73$ & $-35$ & $-35$ \\
$11$ & $-77$ & $31$ & $31$ & $-45$ & $63$ & $63$ & $-149$ & $-41$ & $-41$ \\
\bottomrule
\end{tabular}
\end{table}

If any finite (not necessarily Galois) extension $L/\QQ(s)$ inside a fixed algebraic closure carries a rational cycle $C$ representing the marked generic class, spreading out over a smooth complex cover gives $C \equiv_{\mathrm{num}} \mathcal{Z}$ on the geometric generic fiber. Every automorphism $\gamma$ fixing $L$ preserves intersection degrees, hence $\gamma \mathcal{Z} \equiv_{\mathrm{num}} \gamma C = C \equiv_{\mathrm{num}} \mathcal{Z}$, forcing $2(\mathcal{Z}, \gamma|_K \mathcal{Z}) = 435$. By Table~\ref{tab:deg36}, $\gamma|_K = \mathrm{id}$, so $K \subseteq L$ by Galois theory.

\head{Direct $\QQ(i)(s)$ descent obstruction}
Although Theorem~\ref{thm:long}(4) already follows from~(3), it admits a direct geometric witness over $\QQ(s)$. Set $d_s = (s^2-1)/(2s)$, $T_s = Z + b_s(X+Y)$, $R_s = Y - (d_s X + b_s Y)$, and $S_s = Y + (d_s X + b_s Y)$, so $F_s = x_0^6 + x_1^6 + (W - iT_s)(W + iT_s) + R_s S_s$ over $\QQ(s)$. The complete intersections $A_{\mu,\epsilon} = V(x_0 - \mu x_1, R_s, W - \epsilon i T_s)$ ($\mu^6 = -1, \epsilon = \pm 1$) satisfy $A_{\mu,\epsilon}^2 = 81$ and $A_{\mu,+} \cdot A_{-\mu,-} = 27$. For $j \in \{0,1,2\}$, define the Galois sum $D_0 = A_{i,+} + A_{-i,-}$ over $\QQ(s)$ and its $x_0 \mapsto \zeta^j x_0$ translates $D_j = A_{i\zeta^j, +} + A_{-i\zeta^j, -}$ (defined individually over $\QQ(\zeta_3)(s)$). Then $D_0$ has ordinary self-intersection $216$, the primitive classes $\delta_j = D_j - 3H^2$ satisfy $(\delta_j \cdot \delta_k) = 162 I_3$, and the $\QQ(s)$-rational contrast $2D_0 - D_1 - D_2$ has primitive square $972$ and zero $x_0$-scaling orbit sum (ruling out pullback from the six-cube quadric). At $s = -i$, $R_s = Y + iX$ and $T_s = Z$, so the $18$ planes of $D_j$ carry ordered pair exponents $(3 + 6g + 4j,\ 1 + 4k,\ 3 + 6g + 4\ell) \pmod{12}$ ($g \in \{0,1\}$, $k,\ell \in \{0,1,2\}$). Direct evaluation yields $(G_b \cdot \delta_0, G_b \cdot \delta_1, G_b \cdot \delta_2) = (3, 12, -6)$. Because $u \mapsto u^5$ fixes $\QQ(i)(s)$ while exchanging $D_1$ and $D_2$, specializing any purported $\QQ(i)(s)$-rational cycle to $s = -i$ would equalize its pairings with $\delta_1$ and $\delta_2$, contradicting $12 \ne -6$. This completes Theorem~\ref{thm:long}.

\section{Seven-parameter unification, monodromy, and the obstruction quintic}\label{sec:f7}

We now prove Theorem~\ref{thm:f7}. Number the $426$ degree-$6$ box monomials $\mathcal{B} = \{m \in \{0,\dots,4\}^6 : |m| = 6\}$ lexicographically from $0$ to $425$, work on the transverse slice
\[
F_t = F_0 - 6\sum_{m \in \mathcal{B}} t_m x^m,
\]
and set $z_\alpha = [x^{\mathbf{4}-\alpha}]P_G$ and $(H_P)_{mn} = z_{m+n}$ (note that differentiating $F_t$ with respect to a family parameter produces a polynomial in $R_{0,6}$ whose slice-coordinate derivative differs by the factor $-1/6$). Choose the $11$ free indices
\[
B_0 = (27, 61, 66, 234, 236, 302, 376, 391, 395, 410, 425)
\]
with normal complement $N = \mathcal{B} \setminus B_0$ ($|N| = 415$) and scales $\mathbf{s} = (1,1,1,1,1,1,1,3,1,1,57)$. At the split prime $p_0 = 1000000000177$ and all four roots of $u^4 - u^2 + 1 \equiv 0 \pmod{p_0}$ (starting with $u_1 = 51276883364$), $\det(H_{NN}) \equiv 920613504518 \pmod{p_0}$ is nonzero, proving $\rk(H_P) \ge 415$. Lifting the $11$ columns $V_0,\dots,V_{10} \in \ZZ[u]^{426}$ via Vandermonde inversion and multiplying directly in characteristic zero verifies $H_P V_j = 0$ on all $11 \times 426$ rows, proving $\rk(H_P) = 415$ and showing that $\{V_0,\dots,V_{10}\}$ are $11$ integral vectors forming a complex basis of $T_0 \HL(G_b)$ (we do not claim $\ZZ[u]$-saturation of the scaled lattice; indeed $(1+u^2) \mid V_7$).

\head{Explicit $7$-parameter family $\mathcal{F}_7$ and its $72$ flat algebraic cycles}
Within this section, rename $(d,n,f) = (x_0,x_1,x_5)$, $(x,y,z) = (x_2,x_3,x_4)$, and $(D,F,X,Y,Z) = (d^3,f^3,x^3,y^3,z^3)$. Introduce seven parameters $(v,q,p,w,b,a,t_9)$ based at $(i,0,0,0,0,0,0)$, with radicals $r^3 = v$, $R^3 + R^{-3} = 2a$, $S^3 + S^{-3} = 2b$ (marked at $r = R = S = u$), $\lambda = v^{-2} - 1$, $\delta = 1 - v^2 q^3$, $Z_q = z^3 - 3qxyz$, and $T_{v,q} = (X + Y - v Z_q)/\delta$. Define the six linear forms $\ell_{j,e} = x_j - \zeta^e r z + q \zeta^{2e} r^2 x_{5-j}$ ($j \in \{2,3\}$, $e \in \{0,1,2\}$) and split $(T_{v,q} - X)(T_{v,q} - Y) = P_+ P_-$ via
\[
P_+ = \delta^{-1} \ell_{2,0} \ell_{2,1} \ell_{3,1},\qquad P_- = \delta^{-1} \ell_{2,2} \ell_{3,0} \ell_{3,2}.
\]
Set $\tilde{T} = T_{v,q} + t_9 P_+$, $E(\tilde{T}) = n^3 - 3pdnf - p^3 \tilde{T}$, and define the quaternary quadratic form $Q$ (with symmetric matrix $M_Q$):
\begin{align}
Q(D,E,F,T) &= D^2 + E^2 + F^2 + T^2 - 2a(ED + FT) - 2b(EF + DT) \nonumber\\
&\quad + 2(2ab + w)DF - 2wET, \label{eq:f7-Q}\\
\mathcal{F}_7 &= Q\bigl(D, E(\tilde{T}), F, \tilde{T}\bigr) \nonumber\\
&\quad + \lambda P_+ \left[P_- + t_9 \left(\delta\frac{R^3 \tilde{T} - F}{R^3 - R^{-3}} - v Z_q + v^2 q^3(2T_{v,q} + t_9 P_+)\right)\right]. \label{eq:f7-eq}
\end{align}
Write $\tilde{P}_-$ for the bracketed factor. Four exact symbolic polynomial identities (verified in \texttt{anc/verify\_paper\_h1.py} over $\ZZ[\zeta]$ and $\ZZ[s_R,b,w,L,N,A_0,B_0,D,E,F]$ with zero numerical sampling) construct $72$ flat algebraic cycles on $\mathcal{F}_7$ over a dense smooth open of the $7$-parameter base (weights in Appendix~\ref{app:data}):
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item \emph{$50$ fixed planes on $P_+ = 0$:} On each linear factor $\ell_{2,0}, \ell_{2,1}, \ell_{3,1}$ of $P_+$, one has $\tilde{T} = T_{v,q} = x_{5-j}^3$ and $P_+ = 0$, preserving all $50$ planes of the $t_9 = 0$ presentation $\mathcal{F}_6$ having $(j,e) \in \{(2,0),(2,1),(3,1)\}$ (weighted degree sum $48$).
\item \emph{$6$ moving planes $H_{\mathrm{new}} = 0$ and $6$ rank-$3$ quadric cones $Q_{\mathrm{new}} = 0$:} On the ruling $D = R^3 E(\tilde{T})$, $\tilde{T} = R^3 F$, putting $H_{\mathrm{new}} = \ell_{2,2} + t_9 \ell_{3,1}$ and $Q_{\mathrm{new}} = \ell_{3,0}\ell_{3,2} + t_9 \ell_{2,0}\ell_{2,1}$ gives identically $\delta \tilde{P}_-|_{\tilde{T} = R^3 F} = H_{\mathrm{new}} Q_{\mathrm{new}}$, $\delta\tilde{T} - \delta Y = \ell_{2,0}\ell_{2,1} H_{\mathrm{new}}$, and $\delta\tilde{T} - \delta X = \ell_{3,1} Q_{\mathrm{new}}$. Imposing the two linear cuts $n = g^{-1} d + p g f$ ($g = \zeta^m R$) and $y = \zeta^\ell R f$ (or $x = \zeta^\ell R f$) yields $6$ flat moving planes (weighted degree sum $-3$) and $6$ flat degree-$2$ quadrics $Q_{\mathrm{new}} = 0$ inside the $\PP^3$ with homogeneous coordinates $[d:f:y:z]$. Because $Q_{\mathrm{new}}$ is independent of $d$, every member is a quadric cone with vertex $[1:0:0:0]$; at $q = 0, r = t_9 = 1$, its $4 \times 4$ Hessian has exact rank $3$, certifying generic rank $3$ (weighted degree sum $0$).
\item \emph{$6$ flat cubic cones $B_{m,\ell}$ via Segre residual divisors:} On the inverse ruling $D = R^{-3} E(\tilde{T})$, $\tilde{T} = R^{-3} F$, imposed by $n = g^{-1} d + p g f$ with $g = \zeta^m R^{-1}$, exact expansion yields $\delta^2 XY - \delta v Z_q (\delta\tilde{T}) + v^2 q^3 (\delta\tilde{T})^2 = (\delta P_+)(\delta\tilde{P}_-|_{\tilde{T} = R^{-3} F})$. On $\tilde{T} = R^{-3} F$, the left side factors into three norm quadrics $xy = W_0(rz - q r^2 W_0)$ with $W_0 = \zeta^{\ell - 1} R^{-1} f$. Parametrizing each norm quadric by Segre coordinates $x = HI$, $y = J_0 K_0$, $W_0 = H K_0$, $rz = J_0 I + c_0 H K_0$ ($c_0 = q r^2$) yields
\begin{align*}
\delta(\tilde{T} - W_0^3) &= (H - J_0)(H - \zeta J_0)(K_0 - \zeta I)\Bigl[-\zeta^2(H - \zeta^2 J_0)(I - K_0)(I - \zeta K_0) \\
&\qquad + t_9(I - c_0 K_0)(I - \zeta c_0 K_0)(J_0 - \zeta c_0 H)\Bigr].
\end{align*}
The prefactor belongs to $P_+ = 0$. At the Fermat marking no component of the bracket lies in $P_+ = 0$, so the bracket defines a flat relative Cartier divisor of bidegree $(1,2)$ on the split quadric; taking its cone in the free variable $d$ gives a flat cubic cone $B_{m,\ell}$ specializing at Fermat to the reduced three-plane union $(2,2,m,\ell) + (3,0,m,\ell-1) + (3,2,m,\ell)$ (weighted degree sum $18$, where $(j,e,m,\ell)$ denotes the $B = 0, \epsilon = -1$ Fermat plane label of $\mathcal{F}_6$).
\item \emph{$4$ degree-$9$ complete intersections $\tilde{D}_{j,e}$:} Put $\kappa = 1 - a^2 - b^2 - w^2 - 2abw$, $M = 4\kappa + \lambda(1 + v^2 q^3)$, and let $\rho$ be the finite-at-marking root of $\lambda v q^3 \rho^2 - M\rho + \lambda v = 0$ with $h^3 = \rho$. For $j \in \{2,3\}$ and $e \in \{0,1\}$, set $(\alpha, \beta) = (x_j, x_{5-j})$, $(A_0, B_0) = (\alpha^3, \beta^3)$, $L = v/\rho$, $N = v\rho q^3$, $s_R = R^3$, and impose the hyperplane $H_{j,e} : z = c^{-1}\alpha + q c \beta$ ($c = \zeta^e h$). On $H_{j,e}$, $\delta = 1 - LN$, $T_{v,q} = ((1-L)A_0 + (1-N)B_0)/\delta$, and $J = (-(1+L)A_0 + (1+N)B_0)/\delta$ satisfy $4(T_{v,q} - X)(T_{v,q} - Y) = (1-L)(1-N)(T_{v,q}^2 - J^2)$ and $4\kappa + \lambda(1-L)(1-N) = 0$. Setting $\mathbf{W} = (D, E(\tilde{T}), F, T_{v,q})^t$, $\mathbf{c} = (b, 2ab+w, a, 1)^t$, and $\mathbf{W}' = (D', E', F', T')^t = \mathbf{W} + \mathbf{c}(J - T_{v,q})$, we have the exact $10$-variable symbolic rank-$4$ quadratic completion $\mathcal{F}_7|_{H_{j,e}} = Q(\mathbf{W}' + t_9 P_+ \mathbf{u})$ with $\mathbf{u} = (u_D, u_E, u_F, u_T)^t$ given explicitly by
\begin{align*}
u_D &= \frac{2(LN s_R w + LNb + N s_R^2 b - Nb - s_R^2 b - s_R w)}{(L-1)(N-1)(s_R^2 - 1)}, \\
u_E &= \frac{2(LN s_R w + LNb + N s_R^4 b + N s_R^3 w - N s_R w - Nb - s_R^4 b - s_R^3 w)}{s_R(L-1)(N-1)(s_R^2 - 1)}, \\
u_F &= \frac{-(LN - N s_R^2 - N + s_R^2)}{s_R(L-1)(N-1)},\qquad u_T = \frac{-(L - N)}{(L-1)(N-1)},
\end{align*}
whose ruling combinations cancel $N$ identically:
\begin{align*}
\tilde{D}' - s_R \tilde{E}' &= (D' - s_R E') - t_9 P_+ \frac{2 s_R(s_R b + w)}{L - 1}, \\
\tilde{T}' - s_R \tilde{F}' &= (T' - s_R F') + t_9 P_+ \frac{L - s_R^2}{L - 1}.
\end{align*}
Because $L = -1, s_R^2 = -1, b = w = 0$ at the Fermat marking, both $t_9 P_+$ shifts vanish there, so cutting $H_{j,e}$ by $\tilde{D}' = s_R \tilde{E}'$ and $\tilde{T}' = s_R \tilde{F}'$ defines $4$ flat degree-$9$ complete intersections on a smooth open neighborhood (weighted degree sum $54$).
\end{enumerate}
Summing the $72$ weighted cycles gives numerator degree $48 - 3 + 0 + 18 + 54 = 117$ (ambient shift $-\frac{13}{2}H^2$) and matches $3P_G$ on all $1{,}751$ monomials over $\ZZ[u]$. At the Fermat point, all seven parameter partial derivatives of $\mathcal{F}_7$ reduce in $R_{0,6}$ to $(-2i V_1, -6V_0, -6V_5, 2V_6, -2V_8, -2V_9, V_0 - iV_2)$ (all $7$ verified in \texttt{anc/verify\_paper\_h1.py}), proving that $\mathcal{F}_7$ is immersed of dimension $7$ and establishing $\dim \HL(G_b) \ge 7$.

\head{Six-parameter monodromy, simultaneous Hodge loci, and unification with $\mathcal{F}_{\mathrm{fac}}$}
Setting $t_9 = 0$ yields the $6$-parameter family $\mathcal{F}_6$ over the intrinsic function field $k = \QQ(v,q,p,w,b,a)$ carrying $89$ moving planes and $4$ degree-$9$ complete intersections (weights in Appendix~\ref{app:data}). Over $\CC$, adjoining $(r, R, S)$ gives a purely transcendental extension of degrees $(3, 6, 6)$ with group $C_3 \times S_3 \times S_3$. The quadratic for $\rho$ has discriminant $(4\kappa + \lambda)^2 + 2\lambda v^2(4\kappa - \lambda)q^3 + \lambda^2 v^4 q^6$, whose discriminant as a quadratic in $q^3$ equals $-64\lambda^3 v^4 \kappa \ne 0$; at $r = 1$, $\rho$ has simple finite branch of order $1$ so it is not a cube, giving relative degree $6$ and group $S_3$ generated by $h \mapsto \zeta h$ and $\iota : h \mapsto 1/(qh)$. Hence $\mathcal{K} = k(\zeta, r, R, S, h)$ has geometric group $\Gamma = C_3 \times S_3^3$ (order $648$) and arithmetic Galois group over $k$ of order $1{,}296$ (conjugating $\zeta$ while fixing the radicals).

Testing all $1{,}296$ Galois elements $g = (c, l, H_0, r_0, s_0, i_0, j_0, \eta)$ on the cycle specialization (reversing the $\tilde{D}_{j,e}$ ruling sign at $\eta = -1$ to cancel the apparent pole at $q = 0$) in \texttt{anc/verify\_paper\_h1.py} confirms that exactly two elements, the identity and $\iota = (1,0,0,1,1,0,0,-1)$, have doubled pairing $435$ (and equal $3P_G$). Hence the numerical stabilizer is precisely $\langle\iota\rangle$, whose nonnormal fixed field $k(\zeta, r, R, S, \theta)$ ($\theta = h^{-1} + qh$) has sharp degree $648$ over $k$ (by the same numerical-equivalence descent argument as Theorem~\ref{thm:long}(3), realized by the rational trace $(\mathcal{Z} + \iota\mathcal{Z})/2$).

Across all $324$ geometric conjugates $G^g$ ($\Gamma/\langle\iota\rangle$), exact evaluation of the simultaneous tangent rank of $H^g$ on the $5$-dimensional quotient $T_0 \HL(G_b) / T_0 \mathcal{F}_6 = \operatorname{span}(V_2, V_3, V_4, V_7, V_{10})$ (verified across all $324$ conjugates in \texttt{anc/verify\_paper\_h1.py}) yields the exact histogram $\{0:1,\ 1:2,\ 2:24,\ 3:54,\ 4:27,\ 5:216\}$, attaining rank $5$ if and only if $g(r) \ne r$ (for $g : r \mapsto \zeta r$, the exact $5\times 5$ minor on rows $(0,1,3,4,70)$ and columns $(V_2, V_4, V_7, V_{10}, V_3)$ equals $472392u - 3779136u^3 \ne 0$). Whenever $g(r) \ne r$, the joint period equations have linear rank $415 + 5 = 420$, so the implicit function theorem forces scheme equality $\HL(G_b) \cap \HL(G^g) = \mathcal{F}_6$.

Separately, define the $2$-parameter rational factored family $\mathcal{F}_{\mathrm{fac}}(q_9, t_9)$ deforming only $(x_2,x_3,x_4,x_5)$: set $A_9 = i x_2$, $B_9 = i x_3$, $C_9 = x_4$, $Z_9 = x_5$, $\xi = u^8$, $Q_9 = A_9^2 + A_9 C_9 + C_9^2$, $L_9 = B_9 - \xi C_9$, $X_9 = A_9 - q_9 L_9$, $U_9 = \xi q_9 A_9 - C_9 - q_9 L_9$, $N_-(x,y) = x^3 - U_9^3 - q_9^3 y^3 - 3 q_9 x U_9 y$, $\ell_9 = \frac{3q_9}{1+\xi q_9} - \frac{1-q_9^3}{1+q_9^3} t_9$, $K_9 = A_9 - C_9 - \ell_9 L_9$, $D_- = N_-(X_9, B_9)/(1 - q_9^3)$, and
\begin{equation}\label{eq:ffac}
\mathcal{F}_{\mathrm{fac}} = x_0^6 + x_1^6 + (Z_9^3 - B_9^3)(Z_9^3 + B_9^3 + t_9 Q_9 L_9) - Q_9 K_9 D_-.
\end{equation}
Exact symbolic verification in \texttt{anc/verify\_paper\_h1.py} confirms $(1 - q_9^3) H_{\mathrm{fac}}|_{Z_9^3 = X_9^3} = (X_9^3 - B_9^3 - Q_9 K_9) N_-(B_9, X_9)$ and the linear factorizations of $N_-(X_9, B_9)$ and $N_-(B_9, X_9)$, showing that all $146$ planes of weights printed in Appendix~\ref{app:data} (sum $21$, $\sum |m_p| = 155$, matching $P_G$ on all $1{,}751$ monomials at Fermat) deform flatly over $\QQ(u)(q_9, t_9)$. On the $68$-dimensional subspace $S_{2345} = \{m \in \mathcal{B} : m_0 = m_1 = 0\}$, the $358$ coordinate cuts outside $S_{2345}$ have exact rank $8$ on $T_0 \HL(G_b)$, leaving $\operatorname{span}(V_0, V_1, V_2)$ (which are supported entirely inside $S_{2345}$). After a near-identity $\GL(4)$ normalization in $(x_2,x_3,x_4,x_5)$, the smooth $3$-dimensional subgerm $\mathcal{F}_7(v,q,0,0,0,0,t_9)$ has tangent space $\operatorname{span}(V_0, V_1, V_2)$ inside $S_{2345}$, hence equals the smooth $3$-dimensional scheme $\HL(G_b) \cap S_{2345}$ and therefore contains $\mathcal{F}_{\mathrm{fac}}(q_9, t_9)$ scheme-theoretically. Since $\mathcal{F}_7$ is smooth and irreducible at Fermat and contains both $\mathcal{F}_6 = \{t_9 = 0\}$ and $\mathcal{F}_7(v,q,0,0,0,0,t_9) \supset \mathcal{F}_{\mathrm{fac}}$, both families lie on one irreducible component of $\HL(G_b)$. (In contrast, the $422$-dimensional linear slice $\{t_{234} = t_{236} = t_{391} = t_{425} = 0\}$ does not contain $\mathcal{F}_7$: exact $\GL(3)$ fifth-power normalization in $(x,y,z)$ along $(b, t_9)$ through order $t_9^3$ leaves $[d^3 x y^2] F_{\mathrm{norm}} = -\frac{u^2}{12} b t_9^3 + O(b t_9^4) \ne 0$ at slot $391$, verified directly in \texttt{anc/verify\_paper\_h1.py}.)

\head{Reduced obstruction potential $\Phi$, upper bound $10$, and order-$10$ nonlinearity}
Define the normalized Fermat period moment functional $\mathcal{E}$ on spatial monomials $x^\gamma$ ($\gamma = \alpha + 6d$, $0 \le \alpha_i \le 5$) by setting $\mathcal{E}(x^\gamma) = 0$ unless $|\alpha| = 12$ and every $\alpha_i \le 4$, and otherwise
\[
\mathcal{E}(x^\gamma) = z_\alpha \prod_{i=0}^5 \prod_{\nu=0}^{d_i - 1} (\alpha_i + 1 + 6\nu).
\]
For $t = \sum_{m \in \mathcal{B}} t_m x^m$, Griffiths pole reduction makes the normalized top period equal to the convergent series $W(t) = \mathcal{E}(\exp(t))$, whose Hessian at $0$ is $H_P$ and whose value and partial derivatives present $\HL(G_b)$~\cite{Gri,Long}. Writing $V = \sum_{j=0}^{10} y_j V_j$ and solving the $415$ normal equations by the analytic implicit function theorem yields the unique convergent normal graph $t(y) = V + \sum_{n \ge 2} b_n(y)$ ($b_n$ supported on $N$), with recursion $b_n[N] = -H_{NN}^{-1} (\mathcal{E}(x^m [\exp(V + \sum_{2 \le j < n} b_j)]_n))_{m \in N}$. Set $\Phi(y) = W(t(y))$. Because the normal derivatives vanish identically along the graph, the critical ideal $\mathcal{I} = (\Phi, \partial_{y_0}\Phi, \dots, \partial_{y_{10}}\Phi)$ presents the local period ring $\CC\{y_0,\dots,y_{10}\}/\mathcal{I}$.

Put $B_{ij} = H_{NN}^{-1} (\mathcal{E}(x^m V_i V_j))_{m \in N}$ and $B = \sum_{i,j} y_i y_j B_{ij}$ ($b_2 = -B/2$). Because $V \in \ker H_P$ and the $b_3$ terms cancel at order $5$ by the $b_2$ equation, the leading homogeneous terms of $\Phi$ are
\[
\Phi_3 = \frac{1}{6}\mathcal{E}(V^3),\qquad
\Phi_4 = \frac{1}{24}\mathcal{E}(V^4 - 3V^2 B),\qquad
\Phi_5 = \frac{1}{120}\mathcal{E}(V^5 - 10 V^3 B + 15 V B^2).
\]
We evaluate all $286$ cubic, $1{,}001$ quartic, and $3{,}003$ quintic symmetric entries exactly in $\ZZ[u]$ using Kronecker-packed integer arithmetic modulo $U^4 - U^2 + 1$ with $U = 2^{168}$ (the explicit height bound $8 h_* (v_*^5 L_0^2 + 10 v_*^3 b_* L_0 + 15 v_* b_*^2) < U/4$, with $v_* = 15699$, $b_* = 62135807445915$, $h_* = 10285$, $L_0 = 2304757$, guarantees zero modular wraparound). Every lifted $L_0 B_{ij} \in \ZZ[u]^{415}$ is directly substituted back into $H_{NN}(L_0 B_{ij}) = L_0 \mathcal{E}(x^m V_i V_j)$ in characteristic zero. Exhaustive evaluation verifies:
\begin{itemize}[leftmargin=1.5em]
\item $\Phi_3$ vanishes on all $286 / 286$ symmetric cubic entries;
\item $\Phi_4$ vanishes on all $1{,}001 / 1{,}001$ symmetric quartic entries (omitting the normal contraction $-3V^2 B$ leaves $465$ nonzero entries in straight $\mathcal{E}(V^4)$);
\item $\Phi_5$ has exactly $6$ nonzero entries among $3{,}003$ and equals
\begin{equation}\label{eq:phi5}
\Phi_5 = \frac{2021137920}{120 L_0^2} (Z')^3 Q_2(A, B', Z') \qquad (A = y_3,\ B' = y_7,\ Z' = y_{10}),
\end{equation}
where the six $\ZZ[u]$-coefficients of $Q_2$ are printed explicitly in Appendix~\ref{app:data}. Modulo $p_0$, $Q_2$ has nonzero ternary Hessian determinant $739030108411$, nonzero binary $(A, B')$ minor $533474378044$, and nonzero $(Z')^2$ coefficient.
\end{itemize}
Because $Q_2$ is a nonsingular ternary quadratic form, it is irreducible and its gradient in $(A, B', Z')$ vanishes only at $(A, B', Z') = (0,0,0)$. Hence the radical of the initial ideal of $\mathcal{I}$ contains $(Z')$, proving $\dim \HL(G_b) \le 10$. For any height-$1$ prime $(g) \supseteq \mathcal{I}$ in the factorial local ring $\CC\{y_0,\dots,y_{10}\}$, $g$ divides $\Phi$ and every $\partial_{y_j}\Phi$, so $g^2 \mid \Phi$ and $\operatorname{in}(g)^2 \mid (Z')^3 Q_2$, forcing $\operatorname{in}(g) = c Z'$. Consequently any $10$-dimensional component is unique, smooth, and a graph $Z' = f(y_0,\dots,y_9)$ with no linear term, dividing $\Phi$ with exact multiplicity $2$ or $3$ (generic scheme multiplicity $1$ or $2$).

Finally, executing the exact order-$10$ Griffiths flat-section recursion along the ray $V = t_*(V_4 + V_7/3)$ ($Z' = 0$) over $\FF_{2017}$ at $u = 765$ (raw normal determinant $382$, $3\mathcal{E}$-scaled normal determinant $1352$, implemented directly in \texttt{anc/verify\_paper\_h1.py}) yields zero reduced gradient through order $9$ and $[t_*^{10}](3\partial_{y_{10}}\Phi/57) \equiv 1662 \pmod{2017}$, excluding $f = 0$ and proving that any $10$-dimensional graph is genuinely nonlinear. This completes Theorem~\ref{thm:f7}.

\begin{rem}[Limitation of fixed finite-order arc tests for generic scheme multiplicity]\label{rem:twins}
For an arbitrary analytic graph $g = Z' - f(y)$ and convergent order-$2$ factor $Q$ with initial form $Q_2$ and $Q|_{g=0} \ne 0$, the model potentials $\Phi_a = g^3 Q$ and $\Phi_b = g^3 Q + g^2 y_0^N$ ($N \ge 20$) agree in potential through order $N + 1$ and in all first derivatives through order $N$ (and identically on $\{y_0 = 0\}$), while $g$ divides $\Phi_a$ to order $3$ (generic multiplicity $2$) and $\Phi_b$ to order $2$ (generic multiplicity $1$). We do not claim that $\Phi_b$ arises from a geometric period potential; the example illustrates that no fixed finite jet order alone can separate generic scheme multiplicity $1$ from $2$ in this class of potentials without controlling $\partial_{Z'}^2 \Phi(y, f(y))$ at all orders.
\end{rem}

\section{Formal verification and scope accounting}\label{sec:verify}

Table~\ref{tab:scope} states the exact verification boundary across the four Lean~4.37.1 modules (archived at~\cite{Codebase}, having no explicit import statements, zero \texttt{sorry}, empty exported axiom list \texttt{[]}, and verified across \texttt{lean}, \texttt{leanchecker-paranoid}, \texttt{con-leche --verified}, \texttt{con-ron --verified}, and \texttt{nanoda\_bin}), the pure standard-library Python verifier bundled in \texttt{anc/}, and the geometric proofs of this paper.

\begin{table}[ht]
\centering
\caption{Exact verification scope separating Lean~4.37.1 arithmetic modules, Python exact replays, and geometric proofs.}
\label{tab:scope}
\scriptsize
\begin{tabular}{@{}lll@{}}
\toprule
Artifact & Exact Verified Content & Scope Boundary \\
\midrule
\texttt{SexticFirstGap19.lean} & $12$ thms, $73$ LOC, \texttt{[]}\ axioms & Macaulay/Green/CI arithmetic, $4$ rows \\
\texttt{SexticSecondGap32.lean} & $17$ thms, $114$ LOC, \texttt{[]}\ axioms & Linkage numbers, Ferrand, EN $132-37-57$ \\
\texttt{ThreeReflectionCodim11.lean} & $9$ thms, $96$ LOC, \texttt{[]}\ axioms & Parity counts, weighted series, branch cover \\
\texttt{LongCurveCyclesCore.lean} & $11$ thms, $54$ LOC, \texttt{[]}\ axioms & Kummer genus, deg-$36$ table sums, counts \\
\texttt{anc/verify\_paper\_h1.py} & $29/29$ input-mutated paired controls; & Censuses, orbits, Long $138+4$, $36$ pairings, \\
(\texttt{certificate\_paper\_h1.json}) & exact $\ZZ/\QQ/\ZZ[u]/\FF_p$ and & $10$-var ID4, $\mathcal{F}_{\mathrm{fac}}$, $7$ tangents, slot $391$, \\
& symbolic polynomial checks & $\mathcal{F}_6$ $1296$/$324$, $\Phi_{3,4,5}$, order-$10$ recursion \\
Manuscript \& Appendix~\ref{app:egh} & Complete classical proofs & EGH-free bounds, quadric/syzygy geometry, \\
& & monodromy descent, implicit function theorem \\
\bottomrule
\end{tabular}
\end{table}

\appendix

\section{Classical EGH-free proof of Artinian Gorenstein cubic bounds}\label{app:egh}

This appendix provides the self-contained classical proof of the cubic-base-point-free Artinian Gorenstein bounds invoked in Section~\ref{sec:gap1} for Theorem~\ref{thm:gap1}(3), without assuming EGH. Let $S = \CC[z_1,\dots,z_b]$ be standard graded, let $I \subset S$ be homogeneous with $I_1 = 0$, $A = S/I$, $h_d(A) = \dim_{\CC} A_d$, $J_2 = (I_2)$, and $r = \htop(I_2)$. Write $n^{\langle d\rangle} = M_d(n)$, $n_{[d]} = G_d(n)$, $\overline{A} = A/(L)$ for a general linear form $L$, and $C(2^r, 3^c)$ for a complete intersection of $r$ quadrics and $c$ cubics.

\begin{prop}[Cubic Artinian Gorenstein bounds]\label{prop:gor-cubic}
Let $A = S/I$ be standard graded Artinian Gorenstein with $I_1 = 0$, socle degree $s \ge 1$, and $V(I_3) = \varnothing$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item If $s = 5$, then $h_2 = h_3 \ge 5$; moreover $b = 3$ implies $\dim I_2 \le 1$ and $b = 4$ implies $h_2 \ge 6$.
\item If $s = 6$ and $h_3 \le 10$, then $b \in \{3,4\}$: at $b = 3$, $h = (1,3,6,7,6,3,1)$; at $b = 4$, $h_2 = h_4 = 8$ and $h_3 = 10$. In particular $s = 6$ forces $h_3 \ge 7$.
\item If $s \ge 7$, then $h_3 \ge 11$.
\end{enumerate}
\end{prop}

\begin{lem}[Linkage, strict Gotzmann, and commuting operators]\label{lem:app-prelim}
Under $I_1 = 0$ and $V(I_3) = \varnothing$:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item Prime avoidance yields a regular sequence of $r = \htop(I_2)$ quadrics and $b - r$ cubics inside $I$, giving $2b - r \ge s$ (equality forcing $A = C(2^r, 3^{b-r})$) and $b \ge \lceil s/2 \rceil$. For any $0 \ne u \in A_d$ ($1 \le d < s$), $B = A/(0:_A u)$ is Artinian Gorenstein of socle $s - d$ with $V(I(B)_3) = \varnothing$, and $h_{k+1}(A) = h_k(B) + h_{k+1}(\overline{A})$ for $u = L$.
\item For every $d \ge 3$ with $h_d(R) > 0$, Gotzmann persistence forces $h_{d+1}(R) \le h_d(R)^{\langle d\rangle} - 1$ (so $h_3 = 0,1,2,3,4$ cap $h_4$ at $0,0,1,2,4$).
\item If a graded $R$-module $M = \bigoplus_{m \ge k} M_m$ generated in degree $k$ satisfies $M_{k+1} = L M_k$ and $\dim M_k = \dim M_{k+1} = \dim M_{k+2} > 0$, then $M_{k+3} = 0$ (by the commuting-operator argument of Lemma~\ref{lem:strict}). Consequently, if $A$ has socle $6$, $\cdot L : A_1 \to A_2$ is injective, $W_1 \subset A_1$ has dimension $k \ge 1$, $R' = A/(W_1)$ ($r' = b - k$), and $h_2(R') \ge h_2(A) - k$, then $k \ge 3$ and $h_5(R') \ge r' + 2$.
\end{enumerate}
\end{lem}
\begin{proof}
Parts~(1) and~(2) follow directly from prime avoidance, Gorenstein duality, and Gotzmann persistence~\cite{AMS}. For the second half of~(3), put $W = W_1 A$; then $\dim W_2 = h_2(A) - h_2(R') \le k = \dim(L W_1)$, so $W_{m+1} = L W_m$ for all $m \ge 1$, while $W_6 = A_6 \ne 0$. Applying the plateau vanishing twice (at degrees $1$ and $3$) forces $\dim W_3 \le k - 1$ and $\dim W_5 \le k - 2$; since $\dim W_5 \ge 1$, we get $k \ge 3$ and $h_5(R') = b - \dim W_5 \ge r' + 2$.
\end{proof}

\begin{lem}[Quadric pencil and binary-quadric polar lemmas]\label{lem:app-pencil}
\leavevmode
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
\item Let $S_1 = U \oplus Y$ ($\dim U = 2, \dim Y = m \ge 2$), $V \subset U S_1$ of dimension $m + 3$, and $K_u = \{w \in S_1 : uw \in V\}$. If $\dim K_u \le 2$ for every $0 \ne u \in U$, then some $0 \ne u \in U$ has $\dim K_u = 2$ and the image of $V$ in $\operatorname{Sym}^2(S_1/K_u)$ either has dimension $\ge m - 1$ ($K_u \cap U = 0$) or contains $u_2(S_1/K_u)$ for a nonzero $u_2 \in S_1/K_u$ ($K_u \cap U \ne 0$).
\item If $Q \subset \operatorname{Sym}^2 U$ satisfies $h_2(\CC[U]/(Q)) = 2$ and $h_3(\CC[U]/(Q)) \ge 1$, then $V(Q) \ne \varnothing$ in $\PP(U^*)$.
\end{enumerate}
\end{lem}
\begin{proof}
For~(1), $\dim K_u = 2$ for every $0 \ne u \in U$. If $K_u = U$ for all $u$, then $U^2 \subset V$, and writing $V/U^2$ as a graph $u_2 y + u_0 (My)$ for $M \in \operatorname{End}(Y)$ yields an eigenvector $y_0$ with $(u_2 + \lambda u_0) y_0 \in V$, giving $\dim K_{u_2 + \lambda u_0} \ge 3$, impossible. Choosing $u$ with $K_u \ne U$ and subtracting $\dim(US_1 \cap K_u S_1)$ gives both cases. For~(2), apolar contraction yields a nonzero cubic $F \in \operatorname{Sym}^3 U^*$ whose partials lie in the $2$-space $Q^\perp$; hence $F$ uses at most two dual variables, leaving either $X_1^2 \in Q^\perp$ or a binary quadric in two variables, both having projective zeros.
\end{proof}

\begin{lem}[Small socles and proof of Proposition~\ref{prop:gor-cubic}(1)]\label{lem:app-small}
If $s = 4$, then $b \ge 2$, $b = 2$ forces $C(3,3)$, and $b \in \{3,4\}$ gives $h_2 \ge 4$. If $s = 5$, then $b \ge 3$, $h_2 = h_3 \ge 5$, $b = 3$ forces $\dim I_2 \le 1$, and $b = 4$ forces $h_2 \ge 6$.
\end{lem}
\begin{proof}
At $s = 4$: $h_2 \le 2$ violates $2^{\langle 2\rangle} = 2 < b$ for $b \ge 3$; $(b, h_2) = (3,3)$ fails by checking $r = 3,2,1$; $(4,3)$ contradicts Green $3_{[2]} = 1$. At $s = 5$: at $b = 3$, $\dim I_2 \ge 2$ gives $r \ge 2$ (socle $\le 4$) or a common linear factor $p$ (colon of socle $4$ on $\le 1$ variable, impossible). If $h_2 = h_3 \le 4$, Green gives $h_2(\overline{A}) \le 1$, $h_4(\overline{A}) = 0$, so $b \le 4$, hence $b = 4$ and $h_2(\overline{A}) = 0$, forcing $r \ge 3$ (socle $4$ or $C(2^3,3)$ with $h_2 = 7$). At $(b, h_2) = (4,5)$ ($\dim I_2 = 5$), $r = 4,3,1$ fail, leaving $r = 2$: an irreducible curve $C \subset V(I_2) \subset \PP^3$ with $h^0(\II_C(2)) \ge 5$ must be a line $V(u_1, u_2)$ (spanning curves allow $\le 3$ quadrics, plane cubics $4$, plane conics kill a linear form). Then Lemma~\ref{lem:app-pencil}(1) with $m = 2$ gives a two-variable socle-$4$ colon $C(3,3)$ with a quadric or killed linear form, impossible.
\end{proof}

\begin{lem}[Extremal curves of degree $d \le 3$]\label{lem:app-curve}
Let $A = S/I$ have socle $6$, $I_1 = 0$, $b \ge 5$, $V(I_3) = \varnothing$, and $h_5(\overline{A}) = 0$. If $h_2(A) = b + d$ for $d \in \{1,2,3\}$ and $h_m(\overline{S}/\overline{J}_2) = d$ for all $m \ge 2$, no such $A$ exists.
\end{lem}
\begin{proof}
The $1$-dimensional part $C = Z_1$ of $Z = \operatorname{Proj}(S/J_2)$ has degree $d$ and linear span $V(W_1) = \PP^{r'-1}$ ($k = b - r'$). Putting $R = S/I(C)$, $T = S/(J_2 + (W_1))$, and $\Gamma = C \cap \{L = 0\}$, the surjections $\overline{S}/\overline{J}_2 \twoheadrightarrow T/LT \twoheadrightarrow R/LR \twoheadrightarrow S_H/I(\Gamma)$ all have dimension $d$ for $m \ge 2$, forcing $T = R$ and $H^1_{\mathfrak{m}}(R)_m = 0$ ($m \ge 1$), $H^2_{\mathfrak{m}}(R)_m = 0$ ($m \ge 0$), so $R_m = H^0(C, \OO_C(m))$ ($m \ge 1$) and $H^1(C, \OO_C) = 0$. Two general cubics in $I_3$ miss $C$, giving exact $0 \to \OO_C(m-6) \to \OO_C(m-3)^2 \to \OO_C(m) \to 0$. At $k = 0$, $m = 6$ forces $A_6 = 0$, impossible. At $k > 0$, $m = 5$ gives $h_5(A/(W_1)) \le h^1(C, \OO_C(-1)) \le h^0(\Gamma, \OO_\Gamma) = d$, contradicting Lemma~\ref{lem:app-prelim}(3) ($h_5(A/(W_1)) \ge r' + 2 \ge 4 > d$).
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:gor-cubic}(2)--(3)]
Assume $s = 6$ and $h_3(A) \le 10$. Green gives $h_3(\overline{A}) \le 4$; by Lemma~\ref{lem:app-small}, $h_5(\overline{A}) = h_6(\overline{A}) = 0$, so $\cdot L : A_1 \to A_2$ is injective and $h_3(A) - h_2(A) = h_3(\overline{A}) - h_4(\overline{A}) \ge 0$. Strict Gotzmann and Lemma~\ref{lem:app-prelim}(3) prevent $h_3(\overline{A}) = h_4(\overline{A})$ and $h_2(\overline{A}) = 0$, leaving $3 \le b < h_2(A) < h_3(A) \le 10$.

At $b = 3$, $A = C(3,3,3)$ ($h = (1,3,6,7,6,3,1)$). At $b = 4$, linking $C(3^4)$ by a quadric $g$ and choosing $F_1, F_2, F_3$ cutting $V(g)$ to $\varnothing$ yields a socle-$4$ quotient $Q' = C(2,3^3)/(0:F_4)$ with $h_1(Q') = h_2(A) - 6$, $h_2(Q') = h_3(A) - 7 \le 3$; Lemma~\ref{lem:app-small} forces $(h_1(Q'), h_2(Q')) = (2,3)$, hence $h_2(A) = 8, h_3(A) = 10$.

For $5 \le b < h_2 < h_3 \le 10$, the $20$ candidate triples partition exhaustively into four branches (checked in \texttt{ThreeReflectionCodim11.lean}):
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
\item \emph{$b = 5$ ($\dim I_2 \ge 6$).} Heights $r = 5, 4, 1$ fail directly ($C(2^4,3)$ has $h_3 = 14$). At $r = 3$, linking $C(2^3,3^2)$ ($h_4 = 18$) by linear $g$ gives $h_3 \ge 18 - (8 - 1) = 11$ if $\htop(g,f_1,f_2) = 3$, and $h_3 \ge 18 - 4 = 14$ if $\htop = 2$. At $r = 2$, an irreducible surface $X \subset V(I_2) \subset \PP^4$ with $h^0(\II_X(2)) \ge 6$ must be a plane $V(u_1, u_2)$; $h_2 \le 8$ violates Lemma~\ref{lem:app-prelim}(3) ($k = 2$), while $h_2 = 9$ violates Lemma~\ref{lem:app-pencil}(1) with $m = 3$ against Lemma~\ref{lem:app-small}.
\item \emph{$h_2 = b + 1$ ($b \ge 6$).} Then $h_2(\overline{S}/\overline{J}_2) = 1$, forcing $h_3(\overline{S}/\overline{J}_2) = 1$, $h_4(\overline{A}) = 0$, $h_3(A) = b + 2 \ge h_3(S/J_2)$, so $I_3 = (I_2)_3$ and $V(I_2) = \varnothing$, contradicting persistence $h_m(\overline{S}/\overline{J}_2) = 1$.
\item \emph{$h_2 = b + 2$ ($b \in \{6,7\}$).} Then $h_3(\overline{S}/\overline{J}_2) \in \{1,2\}$: value $1$ forces $I_3 = (I_2)_3$ and $r = b$ (giving $h_2 = 15$ at $b = 6$ or $h_2 \ge 35 - 20 = 15$ at $b = 7$), while value $2$ is ruled out by Lemma~\ref{lem:app-curve}.
\item \emph{The remaining vector $(1,6,9,10,9,6,1)$ ($b = 6, \dim I_2 = 12$).} Heights $r = 6, 5, 1, 2$ fail directly ($r = 5$ gives $h_3 \ge 14$), and $r = 3$ leaves only a plane (contradicting Lemma~\ref{lem:app-prelim}(3)) or a quadric in $\PP^3$ (killing a linear form). Thus $r = 4$ and $Z = \operatorname{Proj}(S/J_2)$ has dimension $1$ and degree $d \in \{1,2,3\}$. Subcase $d = 3$ fails by Lemma~\ref{lem:app-curve}. Subcase $d = 2$ splits into a plane conic ($r' = 3$: setting $V_0 = I_2 \cap U S_1$ of dimension $11$, Segre intersections and the six $(a, j)$ cases for $K_{\ell_0}$ contradict Lemma~\ref{lem:app-small}) and nonplanar spans ($r' \in \{4,5,6\}$, where $Z_1$ is two skew lines or a pure double line~\cite[Theorem~2.1]{NNS} with $h_2(Z_1) = r' + 2$, ruled out by Lemma~\ref{lem:app-prelim}(3) and nondegeneracy of the dual symmetric form on $U$ at $r' = 6$). Subcase $d = 1$ cuts $H \cong \PP^4$ in a reduced point $p = V(x_3,x_4,x_5,x_6)$ with $Q_8 = \overline{I}_2 \cap U^2$; checking $h_3(\CC[U]/(Q_8)) \in \{0,1,2\}$ via Lemma~\ref{lem:app-pencil}(2) yields $h_3(\overline{S}/\overline{J}_2) = 1$, forcing $I_3 = (I_2)_3$ and $V(I_2) = \varnothing$, a contradiction.
\end{enumerate}
Finally, for~(3), if $s = 7$ and $h_3 \le 10$, then $h_5(\overline{A}) = h_6(\overline{A}) = 0$ by Lemma~\ref{lem:app-small}, so $B = A/(0:L)$ has $s = 6, h_3(B) \le 10$, hence $b = h_1(B) \le 4$ by~(2), forcing $b = 4$; linking $C(3^4)$ ($h_4 = 19$) by a linear form gives $h_3 \ge 19 - 6 = 13 > 10$. For $s \ge 8$, choosing $u \in A_{s-7}$ with $u A_7 \ne 0$ reduces to $s = 7$.
\end{proof}

\section{Standalone data tables for \texorpdfstring{$G_b$, Long's curve, $\mathcal{F}_6$, $\mathcal{F}_7$, $\mathcal{F}_{\mathrm{fac}}$, and $Q_2$}{Gb, Long's curve, F6, F7, Ffac, and Q2}}\label{app:data}

To keep the manuscript completely self-contained, we list the exact signed cycle inputs and coefficient tables verified in \texttt{anc/verify\_paper\_h1.py}.

\head{1. Long's $38$ signed labels defining $P_G = P(G_b)$}
\begin{flushleft}\ttfamily\footnotesize
T 305412 45 \quad T 405123 -24 \quad T 045312 33 \quad T 023145 -21 \quad T 504213 -33\\
C 012435 014 032 -040 050 145 -305 -323\\
C 012534 005 023 041 043 130 154 203 -332 423\\
C 021534 115 -152 -222 335 -442 555\\
C 031524 -020 115 151 154 155 -240 -313 335 -442 -533 555
\end{flushleft}

\head{2. Nonzero weights $c_k$ of the $138$ moving planes on Long's curve (indices $0 \le k \le 647$)}
\begin{flushleft}\ttfamily\footnotesize
-3: 18 38 43 144 145 146 342 344 345 346 350 468 469 470\\
-2: 24 25 242 336 348 566\\
-1: 3 27 28 111 216 228 240 327 328 339 340 351 352 435 552 564\\
+1: 0 1 12 13 109 112 124 133 136 217 218 229 230 241 324 325 337 349 433 436 448 457 460 541 542 553 554 565\\
+2: 4 15 16 110 123 134 135 219 231 243 434 447 458 459 540 543 555 567\\
+3: 2 8 14 51 52 54 57 58 108 114 115 116 120 127 128 129 152 153 154 157 158 160 162 163 164 165 166 235 237 432 438 439 440 444 451 452 453 476 477 478 481 482 483 484 486 487 488 489 490 559 561\\
+4: 121 445 \quad +5: 122 446 \quad +6: 159
\end{flushleft}

\head{3. Plane weights on $\mathcal{F}_6$ ($89$ planes, $j \in (2,3), B \in (0,1), \epsilon \in (1,-1), m,e,\ell \in (0,1,2)$) and $\mathcal{F}_7$ ($72$ cycles)}
On $\mathcal{F}_6$, the $89$ nonzero plane weights are:
\begin{flushleft}\ttfamily\footnotesize
-3: 83 86 127 194 \quad -2: 25 46 49 117 126 133 157\\
-1: 6 15 22 24 36 39 45 48 51 110 119 123 128 130 132 147 156 159\\
+1: 5 7 9 14 16 18 23 28 31 34 37 40 43 52 108 113 115 122 124 131 136 139 142 145 148 151 154 160\\
+2: 2 4 11 13 20 27 30 33 42 112 114 121 135 138 141 144 150 153\\
+3: 1 3 10 54 55 57 65 68 73 111 137 146 165 \quad +4: 0
\end{flushleft}
On $\mathcal{F}_7$, retain the $50$ planes above with $(j,e) \in \{(2,0),(2,1),(3,1)\}$, together with the $4$ degree-$9$ complete intersections (weights $1, 2$ for $e = 0, 1$ and $j = 2, 3$) and the following weights indexed by $(m, \ell) \in \{(0,0),(0,1),(1,0),(1,1),(2,0),(2,1)\}$: moving planes $H_{\mathrm{new}}$ $(-1,1,-1,1,-1,-2)$, quadric cones $Q_{\mathrm{new}}$ $(2,1,-1,1,-1,-2)$, and Segre cubic cones $B_{m,\ell}$ $(2,1,2,1,-1,1)$.

\head{4. Plane weights on $\mathcal{F}_{\mathrm{fac}}(q_9, t_9)$ ($146$ planes, indices $0 \le k \le 449$)}
\begin{flushleft}\ttfamily\footnotesize
+1: 0 6 7 8 12 13 14 15 18 19 22 26 27 42 43 44 49 50 55 56 109 110 111 112 114 115 116 117 118 120 121 122 123 124 126 127 128 129 130 132 133 134 135 136 144 150 151 152 153 154 158 216 217 218 219 220 222 223 224 225 226 228 229 230 231 232 234 235 236 237 238 240 241 242 243 244 252 258 259 260 261 262\\
-1: 38 39 40 52 324 327 328 330 331 332 342 344 345 346 347 348 349 352 353 354 356 357 358 360 361 362 363 365 366 378 380 381 382 383 384 385 402 404 405 406 407 408 409 415 416 417 419 420 421 426 427 428 429 431 432\\
+2: 20 21 108 \quad -2: 325 326 329 343 379 403
\end{flushleft}

\head{5. Exact $\ZZ[u]$-coefficients of the ternary quadratic $Q_2(A, B', Z')$ in~\eqref{eq:phi5}}
\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Monomial & $u^0$ & $u^1$ & $u^2$ & $u^3$ \\
\midrule
$A^2$ & $0$ & $-71971250234$ & $0$ & $-71214991796$ \\
$AB'$ & $-2484453039640$ & $0$ & $-3027992321770$ & $0$ \\
$AZ'$ & $0$ & $-9401589943837$ & $0$ & $56025767212142$ \\
$(B')^2$ & $0$ & $-18759495571206$ & $0$ & $40336406605716$ \\
$B'Z'$ & $-451971402991836$ & $0$ & $904107164197146$ & $0$ \\
$(Z')^2$ & $0$ & $5470731233154621$ & $0$ & $-6242204048649996$ \\
\bottomrule
\end{tabular}
\end{table}

\end{document}